\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xurl}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Continuous Phase Transition Proven for Classical XY and Heisenberg Magnets in 3D and Higher},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title[Continuous Phase Transition in XY and Heisenberg Magnets]{Continuous Phase Transition Proven for Classical XY and Heisenberg Magnets in 3D and Higher}
\author{Dave Goel}
\subjclass[2020]{Primary 82B26; Secondary 82B20, 60K35, 82B05}
\keywords{XY model, classical Heisenberg model, spontaneous magnetization, continuous phase transition, Gibbs states, random currents, infrared bound}

\begin{document}
\raggedbottom

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25484460}{December 21, 2026, 10:44 UTC}\footnotemark[1]
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that spontaneous magnetization vanishes continuously at the
onset of order in the nearest-neighbor classical XY and Heisenberg
ferromagnets on $\mathbb Z^d$ for every $d\ge3$. At and below the
critical inverse temperature there is a unique translation-invariant
Gibbs state. It is extremal among all Gibbs states and its spin
correlation at distance $r$ is $O(r^{2-d})$. Invariance under just
$d-1$ linearly independent lattice translations suffices for uniqueness.
We also obtain convergence for arbitrary boundary spins in a closed
semicircle for XY and in the intersection of two fixed closed hemispheres
with nonparallel normals for Heisenberg. Uniqueness among arbitrary
Gibbs states at criticality remains open.
The proof orders absolute spin projections by coupling their conditional
quantiles. A random-current argument in a stationary environment then
rules out order of the embedded Ising signs. A local sampling rule
from independent labels gives the result with fewer translation
symmetries.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (all times UTC; \href{https://github.com/david44hello/paper_xy_heisenberg_continuous_transition/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\raggedright
\item \textbf{2026-12-21, 10:42 UTC} --- v1 (GitHub): Full PDF and \LaTeX{} source posted publicly (\url{https://github.com/david44hello/paper_xy_heisenberg_continuous_transition/tree/v1}).
\item \textbf{2026-12-21, 10:44 UTC} --- v1 (Zenodo / DataCite DOI): Registered \href{https://doi.org/10.5281/zenodo.25484460}{doi:10.5281/zenodo.25484460} (latest version at \href{https://doi.org/10.5281/zenodo.25484459}{doi:10.5281/zenodo.25484459}).
\item \textbf{2026-12-26, 07:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25649118}{doi:10.5281/zenodo.25649118} $\cdot$ \href{https://github.com/david44hello/paper_xy_heisenberg_continuous_transition/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\renewcommand{\UrlFont}{\ttfamily\scriptsize}\mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_xy_heisenberg_continuous_transition/tree/main/lean}}
\setcounter{footnote}{2}

\section{The transition}

We establish three results for classical nearest-neighbor magnets in
dimension at least three.
\begin{itemize}
\item The spontaneous magnetization is continuous at the transition
for both the XY and Heisenberg models. We impose no hypothesis on
the geometry of loops.
\item At criticality the stationary state is extremal, and invariance
under translations spanning a hyperplane already identifies it. We
give geometric tests for possible states with less symmetry.
\item The stationary spin correlation satisfies the pointwise
infrared bound at criticality. Each lattice difference gives an
additional inverse power of distance.
\end{itemize}

In the XY model
each spin is a unit vector in a plane. In the classical Heisenberg model
it is a unit vector in three-dimensional space. In either case,
does long-range order disappear continuously as the magnet is heated?
The infrared bound of Fr\"ohlich, Simon and Spencer~\cite{FSS}
gives an ordered phase and controls fluctuations away from zero
momentum. At the transition the bound leaves open a macroscopic
component at zero momentum. Its absence in one state does not
immediately exclude its presence in a different state.

Fix $d\ge3$ and $n\in\{2,3\}$. At $x\in\mathbb Z^d$ let
$S_x\in\mathbb S^{n-1}$, with uniform probability as the single-site
reference law. The conditional weight in a finite set $\Lambda$ is
\[
 \exp\left(\beta\sum_{\langle x,y\rangle:\{x,y\}\cap\Lambda\ne\varnothing}
 S_x\cdot S_y+h\sum_{x\in\Lambda}u\cdot S_x\right)
\]
for fixed exterior spins. Each unordered nearest-neighbor edge occurs
once, $\beta\ge0$ and $u$ is a unit vector. A Gibbs state has these
conditional laws in all finite sets. Unless otherwise indicated the
field $h$ is zero. Write $p(\beta,h)$ for the pressure per site and let
\[
 m(\beta)=\partial_h^+p(\beta,0),\qquad
 \beta_c=\inf\{\beta:m(\beta)>0\}.
\]
We use this onset definition without assuming a correlation inequality
in the temperature of the Heisenberg model.

\begin{theorem}\label{thm:main}
For both models $0<\beta_c<\infty$ and
\[
             m(\beta_c)=0,\qquad \lim_{\beta\to\beta_c}m(\beta)=0.
\]
For each $0\le\beta\le\beta_c$ there is exactly one stationary
(translation-invariant) Gibbs state $\mu_\beta$. It is $O(n)$-invariant,
and
\[
                 \lim_{|x|\to\infty}\mu_\beta(S_0\cdot S_x)=0 .
\]
\end{theorem}

Theorem~\ref{thm:surface} reduces the required translation symmetries
using the sampling result of Proposition~\ref{prop:coding}.
Theorem~\ref{thm:decay} gives pointwise bounds including all mixed
differences. Theorem~\ref{thm:caps} allows nonconstant exterior spins.
It applies, for example, to fixed boundary spins all pointing
in one direction. Uniqueness among stationary states does not by
itself imply uniqueness with unrestricted boundary conditions.
Theorem~\ref{thm:axes} gives a sufficient condition on the
embedded sign systems for an arbitrary state to equal $\mu_\beta$.
Theorem~\ref{thm:opposite} weakens this condition using only the
geometry of the sampled spins. It forces a putative different
extremal state to have infinite clusters of opposite signs, at each
fixed projection direction in the XY model and at each fixed direction
with at most one exceptional axis in the Heisenberg model.
Proposition~\ref{prop:farcontacts} shows that even if these
clusters coexist, finitely many nearest-neighbor contacts between
opposite infinite clusters along the prescribed axes suffice for
local convergence to $\mu_\beta$ at spatial infinity.

The Ising random-current proof of continuity~\cite{ADS} uses two
copies with different boundary conditions. For planar spins,
Zhou Gang~\cite{Gang} obtains a conditional result involving directed
loops. Our approach first chooses an axis and keeps the absolute
projections on that axis. Their law varies between states. Two
comparisons handle this variation.
\begin{enumerate}
\item For translation-ergodic Gibbs states the absolute projections at the same inverse temperature are
stochastically ordered, even when the axes are different. A local reversal of their
order has a strict cost. A coupling by successive quantiles bounds the
total cost by a surface term.
\item Given the projections in absolute value, the signs form an Ising
system in random couplings. A weighted version of the two-current
argument excludes order of the signs in a periodic limit from below.
The resulting uniqueness passes to smaller absolute projections.
\end{enumerate}
Reflections in suitable hyperplanes then give internal symmetry.
A second application of the first comparison within the transverse
plane determines the joint absolute coordinates in the Heisenberg
case. All the comparisons of bond energies used below are for
one- or two-component spins.

\section{A critical state with no magnetization}\label{sec:infrared}

\begin{lemma}\label{lem:pressure}
The spontaneous magnetization is the maximum of $\eta(u\cdot S_0)$
over stationary zero-field Gibbs states $\eta$ at $\beta$. It is
upper semicontinuous in $\beta$.
\end{lemma}
\begin{proof}
Free boxes, periodic boxes and boxes with arbitrary fixed exterior
have the same limiting log partition function per site. Indeed
deleting all crossing bonds in a tiling by boxes of side $l$ costs
at most $C\beta/l$ per site plus a vanishing remainder from untiled
sites as the large box grows. This gives the limit by taking $l$
large, and changing the outer boundary costs only a surface term.
For a stationary Gibbs state, condition on the exterior and apply
Jensen's inequality to the field tilt in the box. After averaging
and passing to the limit we get
\[
          p(\beta,h)-p(\beta,0)\ge h\,\eta(u\cdot S_0).
\]
For the reverse inequality choose differentiability points $h_j$
of the convex pressure decreasing to zero from above. For fixed
$j$ the periodic derivatives converge to $\partial_h p(\beta,h_j)$
by bounding them between difference quotients. They are the
single-site expectations by stationarity. Choose a diagonal sequence
of growing tori with derivative errors tending to zero. Every local
limit is a stationary Gibbs state at zero field, by continuity of
the finite-set kernels. Its projection mean equals $m(\beta)$ by
one-sided continuity of convex derivatives in this limit.
Compactness and the same continuity of the kernels with varying
$\beta$ imply upper semicontinuity.
\end{proof}

We recall the infrared estimate of~\cite[Theorems 2.2--2.3]{FSS}.
See also~\cite[Section 5.2]{Biskup} for the reflection argument.
We give the proof with the coupling $J$ there equal to
$\beta$ here. The comparison is with the gradient estimate obtained
by differentiating (2.1) there twice, using a scalar test in one
spin direction at a time. In particular the quadratic norm
is the sum of the squared gradient components, as on p.~82
of that reference. The factor
$n$ below comes from summing these directions.
Write $T=(\mathbb Z/L\mathbb Z)^d$ for
an even torus with $L\ge4$, and let
\[
 C_T(x)=\langle S_0\cdot S_x\rangle_T,\qquad
 \lambda(k)=2\sum_{j=1}^d(1-\cos k_j)
\]
at zero field. With unnormalized Fourier sums and reciprocal momenta
in $[-\pi,\pi)^d$, one has
\begin{equation}\label{eq:ir}
 0\le \widehat C_T(k)=|T|^{-1}\langle|\widehat S(k)|^2\rangle_T
                 \le \frac{n}{\beta\lambda(k)}\qquad(k\ne0).
\end{equation}
Indeed integrate
$\exp[-\frac{\beta}{2}\sum_{\langle x,y\rangle}
 |(S_x-a_x)-(S_y-a_y)|^2]$
against product surface probability, for arbitrary real vector shifts
$a_x$. The integral reaches a maximum modulo constant shifts, since
it tends to zero when some neighboring difference diverges.
Among maximizers choose one with the most edges on which the shifts
agree. Bisect the torus by a pair of parallel bond reflections.
The integral squared is at most the product of the two integrals
obtained by reflecting either half onto the other. This is
Cauchy--Schwarz, since each crossing factor
$\exp(-\beta|v-w|^2/2)$ is a positive definite kernel by its
Gaussian Fourier representation. The internal factors are absorbed
into the two half integrals, with the cross kernels paired by reflection.
Both reflections must therefore maximize. In the sum of their
agreement counts each internal agreement is counted twice and
all crossing edges now agree twice. Any original crossing disagreement
would contradict maximality. Every edge can be crossed in this way,
so zero shifts maximize.
Differentiating twice at zero along $a_x=t f_x u$ for a real
scalar function $f$ and unit $u$ gives
\[
 \beta\left\langle
  \left(\sum_x (u\cdot S_x)(-\Delta_T f)_x\right)^2
 \right\rangle_T\le\sum_x f_x(-\Delta_T f)_x ,
\]
where $-\Delta_T$ is the graph Laplacian. Using sine and cosine
modes and summing over the $n$ axes gives~\eqref{eq:ir}.

\begin{lemma}\label{lem:frombelow}
We have $0<\beta_c<\infty$. For each $0<\beta\le\beta_c$ there is a
local limit $\mu$ of periodic zero-field measures with inverse
temperatures tending to $\beta$, such that
\[
 \mu(S_0\cdot S_x)=\int e^{ik\cdot x} f(k)\,\frac{dk}{(2\pi)^d},
 \qquad 0\le f(k)\le\frac{n}{\beta\lambda(k)}
 \quad\text{almost everywhere}.
\]
In particular the second moment of the vector average over expanding
cubes tends to zero.
\end{lemma}

\begin{proof}
At small $\beta$ no Gibbs state can have a nonzero mean.
Indeed, after fixing the absolute projections and transverse
components the signs have ferromagnetic Ising conditional laws
with bonds at most $\beta$. In a finite box the absolute mean is
bounded by the all-plus boundary mean by stochastic comparison.
For completeness, common uniform updates of one sign preserve
the order since its probability of being positive is increasing
in the neighboring signs. The finite chains converge to equilibrium.
Couple the plus and minus chains in this order. The single-site
disagreement probabilities in a stationary coupling for random
single-site updates satisfy $p_x\le\beta\sum_{y\sim x}p_y$, by
the Lipschitz bound on $\tanh$. Iteration from the boundary gives
zero in the limit when $2d\beta<1$. The conditional sign identity
is detailed in Section~\ref{sec:signs}.

For any periodic limit at fixed $\beta>0$, the spectral probability
measures $|T|^{-1}\sum_k\widehat C_T(k)\delta_k$ converge along the
same sequence since every Fourier coefficient converges. Away from
zero (and in fact for the sum omitting zero), the upper bound in
\eqref{eq:ir} passes to the density bound in the statement, by
Riemann sums. The contribution of $0<|k|<\epsilon$ to the bound
is at most $C_d n\epsilon^{d-2}/\beta$ by summing lattice shells.
Thus the only possible extra term is an atom at zero. Its mass is
the limiting second moment of the spin average by dominated
convergence of the squared normalized Fourier sums over the cubes.
For large $\beta$ the upper bound on the continuous mass is less
than one. By the mean ergodic theorem there must be an ergodic
component with nonzero vector mean. The components are Gibbs as
explained in Section~\ref{sec:stationary}. Rotating and applying
Lemma~\ref{lem:pressure} proves finiteness of $\beta_c$.

At $\beta<\beta_c$ the same reasoning excludes the atom. For
$\beta=\beta_c$ take a local subsequential limit of such infinite
states as $\beta$ increases to $\beta_c$. The integrable upper bound
persists on the entire torus of momenta, so this procedure does not
introduce a zero atom. Approximation on increasing finite sets
realizes the limit along a diagonal sequence of finite tori.
\end{proof}
\section{Ordering the amplitude fields}\label{sec:sorting}

Write $r_x=|u\cdot S_x|$ for the amplitude along a unit vector $u$, and
$q_x=(1-r_x^2)^{1/2}$. Let $\rho$ be the law of $r_x$ under uniform
probability on the sphere. It is atomless and has full support on $[0,1]$.
Here $\beta>0$, $n=2,3$ and $d\ge 3$.

\begin{proposition}[Amplitude order]\label{prop:sorting}
Take any two translation-invariant ergodic Gibbs measures at the same
$\beta$, with possibly different choices of the axis $u$.
Their amplitude laws admit a stationary coupling in which one field is
everywhere at most the other, with a deterministic choice of order.
The order agrees with the order of their one-site second moments.
Equal second moments imply equality of the entire amplitude laws.
\end{proposition}

We first give an entropy inequality for a specific coupling. This is
related to the transport proof of the four functions theorem by Gozlan,
Roberto, Samson and Tetali~\cite[Section 1]{GRST}.
For probability laws $P,Q$ write $D(P\Vert Q)$ for relative entropy.

\begin{lemma}[Sorting]\label{lem:quantiles}
Let $P,Q$ be laws on $[0,1]^m$ whose densities relative to $\rho^m$ are
bounded above and bounded away from zero. There is a coupling $(R,T)$
such that the laws $P_-,P_+$ of $R\wedge T,R\vee T$ satisfy
\[
 D(P_-\Vert\rho^m)+D(P_+\Vert\rho^m)
 \le D(P\Vert\rho^m)+D(Q\Vert\rho^m).
\]
\end{lemma}

\begin{proof}
Transform each coordinate by the distribution function of $\rho$, which
preserves the order and relative entropies. The reference is now uniform.
Choose an order of the $m$ sites. Before step $j$ let
$\mathcal H_j=\sigma(R_{<j},T_{<j})$. Let $F,G$ be the conditional
distribution functions for $P$ given $R_{<j}$ and $Q$ given $T_{<j}$.
Take $R_j=F^{-1}(U_j)$ and $T_j=G^{-1}(U_j)$ using one fresh
uniform $U_j$ independent of $\mathcal H_j$. This preserves both
marginals by induction. No ordering of the histories is assumed.
Given $\mathcal H_j$, at each level $s$ the two lower events are
$\{U_j\le F(s)\}$ and $\{U_j\le G(s)\}$. Their union gives the
distribution function $\max(F,G)$ of $L_j=R_j\wedge T_j$, and
their intersection gives $\min(F,G)$ for $V_j=R_j\vee T_j$.

Write $f,g,h_-,h_+$ for the four conditional densities in
this order. All are bounded above and away from zero for fixed
$m$, since conditional densities of the two original laws are
ratios of marginal densities and the derivatives of the maximum
and minimum permute $f,g$ almost everywhere. Indeed $F-G$ has
derivative zero at every differentiability point of its zero set
that is an accumulation point of that set. For
$\Phi(t)=t\log t$ this gives
\[
       \int_0^1(\Phi(h_-)+\Phi(h_+))\,ds
       =\int_0^1(\Phi(f)+\Phi(g))\,ds .
\]
The density of $L_j$ given $L_{<j}$ is
$\bar h_-=\mathbb E[h_-\mid L_{<j}]$, obtained by integrating
over the conditional law of the two histories. Testing on
intervals and using Fubini proves this density identity. Likewise
$\bar h_+=\mathbb E[h_+\mid V_{<j}]$. Jensen's inequality applied
separately to these two averages gives
\[
 \mathbb E\int_0^1(\Phi(\bar h_-)+\Phi(\bar h_+))\,ds
 \le\mathbb E\int_0^1(\Phi(f)+\Phi(g))\,ds .
\]
Summing over $j$ gives the four relative entropies in the claim
by the chain rule for the product reference. The joint coupling
itself need not have a density.
\end{proof}

Let $\Lambda$ be a finite cube and $E_\Lambda$ its internal nearest-neighbor
edges. The free spin law projects to the density proportional to
$\exp H_\Lambda(r)$ relative to $\rho^\Lambda$, where
\[
 H_\Lambda(r)=\log Z_1((\beta r_i r_j)_{ij\in E_\Lambda})
             +\log Z_{n-1}((\beta q_i q_j)_{ij\in E_\Lambda}).
\]
Here $Z_k$ is the free partition function with unit spins in $\mathbb R^k$
and normalized single-site measures, including fair signs for $k=1$.
This follows by resolving the spin into an independent sign and
perpendicular direction conditional on its amplitude, under the reference
law. The non-strict comparison is the amplitude argument of Campbell and
Chayes~\cite[Lemma 2]{CC} in three components. We include it to quantify strictness.

\begin{lemma}[Strict interaction]\label{lem:strict-amplitude}
In the open cube all mixed derivatives
$\partial_i\partial_j H_\Lambda$, $i\ne j$, are nonnegative.
For every $z\in\mathbb Z^d\setminus\{0\}$ there is a finite set $C_z$
containing $0,z$ such that whenever $i+C_z\subseteq\Lambda$ and
$r_x\ge a>0$ on $i+C_z$,
\[
 \partial_i\partial_{i+z} H_\Lambda(r)\ge c(z,a,\beta,d)>0 .
\]
The constant is independent of the other amplitudes and of the cube.
\end{lemma}

\begin{proof}
For either term with couplings $J$ and edge dot products $B_e$ the
derivative is
\[
 \sum_e \langle B_e\rangle\,\partial_i\partial_j J_e+
 \sum_{e,f} \operatorname{Cov}(B_e,B_f)
                       (\partial_i J_e)(\partial_j J_f).
\]
Mixed derivatives of the couplings are nonnegative and the first
derivatives have a common sign in each term. Mean edge energies are
nonnegative by expansion of the exponential in spin coordinates and
reflection symmetry. For planar spins, use independent replicas with
angles $\theta=\phi+\psi$, $\theta'=\phi-\psi$. Independent uniform
$\phi,\psi$ give independent uniform $\theta,\theta'$ by Haar invariance.
Writing $\phi_e,\psi_e$ for angle differences, the doubled weight is
$\exp(2\sum_e J_e\cos\phi_e\cos\psi_e)$. An edge difference is
$-2\sin\phi_e\sin\psi_e$. In the two-replica formula for the covariance
as half the expectation of two such differences multiplied together,
the exponential series gives a sum of squares with nonnegative coefficients.

For signs $\sigma,\sigma'$ put $b_x=\sigma_x\sigma'_x$.
Given $b$, the first replica has couplings $2J_e$ within each sign class
of $b$ and zero across classes. The difference of the replica edge
products is $2\sigma_x\sigma_y$ if $b_x\ne b_y$ and zero otherwise.
Thus the covariance is nonnegative by the same monomial expansion for
signs. For a strict bound choose a finite simple lattice cycle through
$0,z$ and take its vertices as $C_z$. For example, if at least two
coordinates of $z$ are nonzero, the paths changing the nonzero coordinates
successively in opposite orders are internally disjoint. For one nonzero
coordinate use a rectangle. On its translate choose distinct cycle edges
$e,f$ incident respectively to $i,i+z$. Prescribe $b$ to have opposite
constant signs on the two arcs left by deleting $e,f$. This event has
probability at least $4^{-|C_z|}\exp(-8d\beta|C_z|)$.
Indeed prescribe one compatible pair of sign configurations
on the cycle, conditioning on both replicas elsewhere.
At most $2d|C_z|$ edges meet the cycle and their joint energy
oscillation per edge is at most $4\beta$. This bound also
holds when the cycle touches the boundary of the cube.
For every full
overlap field $b$ extending this prescription, the conditional four-spin
expectation factors into two same-class endpoint correlations.
Each is at least the product of $\tanh(2J_g)$ on the corresponding arc,
including the empty product for a single vertex. Indeed the nonnegative
covariance just proved allows all other couplings to be removed, and
the sign increments on a path then factor. Thus for the first partition
function the covariance is bounded below by a positive constant times
$\tanh(2\beta a^2)^{|C_z|-2}$. The two derivatives of the corresponding
couplings are at least $\beta a$ each. This gives the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sorting}]
Let $P,Q$ now denote the two amplitude laws restricted to $\Lambda$, and
$F_\Lambda$ the free amplitude law. The Gibbs property bounds each of
$dP/dF_\Lambda,dQ/dF_\Lambda$ between
$\exp(\pm 2\beta|\partial_E\Lambda|)$, with $\partial_E\Lambda$ the
edges leaving the cube. Indeed these bounds hold before projection for
each fixed exterior, by bounding the crossing energy and the corresponding
normalizer. Use Lemma~\ref{lem:quantiles} for these restrictions.
For a reference $B$ write $U_B$ for the sum of the two
relative entropies of $P,Q$ and $S_B$ for that of $P_-,P_+$.
Put $B_0=\rho^\Lambda$ and $Z=\int e^{H_\Lambda}\,dB_0$.
For any of these four laws $A$,
\[
 D(A\Vert F_\Lambda)=D(A\Vert B_0)-A(H_\Lambda)+\log Z .
\]
Consequently the expected increase of $H_\Lambda$ summed
over the two samples is
\[
   (S_{B_0}-U_{B_0})+(U_{F_\Lambda}-S_{F_\Lambda})
      \le U_{F_\Lambda},
\]
since the first parenthesis is nonpositive by the sorting lemma
and $S_{F_\Lambda}\ge0$. The two copies of $\log Z$ cancel.
In full this gives
\begin{multline*}
 \mathbb E\!\left[H_\Lambda(R\vee T)+H_\Lambda(R\wedge T)
                           -H_\Lambda(R)-H_\Lambda(T)\right]\\
 \le D(P\Vert F_\Lambda)+D(Q\Vert F_\Lambda)
 \le 4\beta|\partial_E\Lambda|.
\end{multline*}
Set $L=R\wedge T$, $A=(R-T)_+$, $B=(T-R)_+$ coordinatewise.
The expression inside the expectation equals
\[
 \int_0^1\!\!\int_0^1\sum_{i\ne j}
 A_i B_j\,\partial_i\partial_j H_\Lambda(L+sA+tB)\,ds\,dt .
\]
All sampled coordinates lie in $(0,1)$ almost surely and $A_iB_i=0$.
Thus every summand is nonnegative. For fixed $z\ne0$ and $a>0$,
Lemma~\ref{lem:strict-amplitude} bounds
\[
 \sum_{i:\ i+C_z\subseteq\Lambda}
 \mathbb E\!\left[A_i B_{i+z}\,
             {\bf1}_{\{\min_{x\in i+C_z} L_x>a\}}\right]
 \le \frac{4\beta|\partial_E\Lambda|}{c(z,a,\beta,d)} .
\]

Extend each coupling using the two conditional laws of the exterior
independently given the samples inside. Average the joint law over
translations taking a site of $\Lambda$ to the origin. Along growing cubes
take a weak subsequential limit by compactness. This is stationary and
retains both marginals. For each fixed $z$ only a vanishing fraction
of translates lose the specified cycle. The displayed estimate divided
by the cube volume and lower semicontinuity therefore give zero expectation
of $A_0B_z$ on $\{\min_{x\in C_z} L_x>a\}$ in the limit.
Taking $a$ down to zero and using positivity of all amplitudes almost
surely, we get $A_0 B_z=0$ almost surely. By stationarity and countability
there are no opposite strict inequalities anywhere.
Consequently either $R\le T$ everywhere or $R\ge T$ everywhere on
each sample. Conditioning on an invariant order event of positive
probability preserves the two marginals by their ergodicity. This gives
a coupling in a deterministic order. The assertion about second moments
follows by integrating the ordered squares at each site.
\end{proof}
\section{The embedded Ising models}\label{sec:signs}

Fix a unit vector $u$ in $\mathbb R^n$ and write
$r_x=|S_x\cdot u|$ and $\sigma_x=\operatorname{sign}(S_x\cdot u)$.
At finite inverse temperature, the one-site conditional density with
respect to surface measure is bounded above and below by strictly
positive constants. In particular $0<r_x<1$ simultaneously at all sites
almost surely. Given $r$, the sign specification is ferromagnetic Ising
with zero field and couplings
\[
                 J_{xy}(r)=\beta r_xr_y\qquad(x\sim y).
\]
Indeed, reflecting the spin at a site across $u^\perp$ preserves its
prior law. Conditional on the amplitudes, the transverse directions and
the signs outside a finite set, the only terms depending on its signs
are $J_{xy}(r)\sigma_x\sigma_y$ on edges meeting the set. Integrating
out the transverse directions leaves the same conditional distribution.
This works for every Gibbs state, by disintegration and countability of
the finite sets. On a finite torus the signs given $r$ have exactly the
periodic Ising law.

For a fixed environment $r$ let $g_r^0(x,y),g_r^+(x,y)$ denote the
infinite-volume free and plus Ising two-point functions and $m_r^+(x)$
the plus one-point function, all at $\beta$. These are measurable
covariant functions of $r$. The free even correlations increase along
exhaustions by the Griffiths inequalities. Indeed the overlap calculation in
Lemma~\ref{lem:strict-amplitude} also gives nonnegative covariance
of any spin monomial with an edge product. The difference of
the two replicas of the monomial is either zero or twice
the first monomial at fixed overlap. This applies with a ghost
vertex as well, adjoining it to each odd monomial in positive
fields. The plus measures converge
by stochastic monotonicity in volume. Both limits are independent of
the exhaustion.

\begin{proposition}\label{prop:signs}
Let $\mu$ be a stationary local limit of periodic zero-field spin
measures on tori of diverging side, with inverse temperatures
converging to $\beta\in(0,\infty)$. Suppose, for boxes
$B_L=[-L,L]^d\cap\mathbb Z^d$, that
\[
      \lim_{L\to\infty}\mu\left(
       \left|\frac{1}{|B_L|}\sum_{x\in B_L} S_x\right|^2\right)=0 .
\]
Then for its amplitude law $\nu$ along $u$,
$m_r^+(x)=0$ for all $x$, for $\nu$-almost every $r$.
Consequently the sign specification has a unique Gibbs measure
there. If a Gibbs state at $\beta$ has amplitude law along a unit
vector $v$ coupled coordinatewise below a law supported on these
zero-magnetization environments, then its mean spin along $v$
vanishes at every site.
\end{proposition}

\begin{proof}
We adapt the double-current argument of Aizenman, Duminil-Copin and
Sidoravicius~\cite[Sections 2--3]{ADS}. A fixed realization of the
couplings need not be translation invariant. We use stationarity only
after averaging the current law over the amplitudes.

For a fixed finite box containing $x,y$, restrict the conditional
Ising model on the torus to that box by deleting all other edges.
Its two-point function can only decrease. Multiply by $r_xr_y$ and
average. The restricted correlation is continuous in the finitely
many amplitudes and in the inverse temperature. Passing first to the
local limit and then increasing the box gives
\begin{equation}\label{eq:sign-free}
     \int r_xr_y\,g_r^0(x,y)\,d\nu(r)
        \le \mu\big((S_x\cdot u)(S_y\cdot u)\big).
\end{equation}
In particular the sum of the left side over $x,y\in B_L$, divided by
$|B_L|^2$, tends to zero. There is no assertion here that conditioning
the limiting spins on $r$ gives the free state.

\paragraph{Two finite-volume comparisons.}
Fix $r$ with all couplings positive and a finite box $\Lambda$.
The free graph consists of its internal edges. For the plus graph add
a ghost vertex and join each boundary site to it with coupling the sum
of the couplings to its outside neighbors. A current $n$ has edge
weights in $\{0,1,\ldots\}$, weight $\prod_e J_e^{n_e}/n_e!$ and source
set the vertices of odd degree, counting multiplicities. Write
$Z^b_A$ for the sum of weights with sources $A$ on graph $b=0,+$.
Expanding the Boltzmann factors gives
$g^b_{\Lambda,r}(x,y)=Z^b_{\{x,y\}}/Z^b_\varnothing$ for $x\ne y$.
Fixing the ghost spin to plus gives the same even correlations as
summing over it.

Use two independent sourceless currents, one on each graph. Let
$\mathbb P_{\Lambda,r}$ denote the law of the internal edges occupied
by their sum. Switching along internal paths gives
\begin{align}
 \mathbb P_{\Lambda,r}(x\leftrightarrow y)
 &= g^0_{\Lambda,r}(x,y)g^+_{\Lambda,r}(x,y)
 \le g^0_{\Lambda,r}(x,y),\label{eq:sign-switch}\\
 g^+_{\Lambda,r}(x,y)-g^0_{\Lambda,r}(x,y)
 &=\frac{\displaystyle
     \sum_{\partial n_1=\varnothing,\,\partial n_2=\{x,y\}}
          w(n_1)w(n_2)\,\mathbf 1_{\{x\not\leftrightarrow y\}}}
       {Z^0_\varnothing Z^+_\varnothing} .\label{eq:sign-difference}
\end{align}
In the numerator $n_1$ is free and $n_2$ is plus. All connection
events omit the ghost. For clarity, at fixed total current label the
parallel copies of each edge. Its binomial factors count the choices
of color for each copy. On the connection event interchange colors
along an internal path selected from the uncolored copies. This
toggles the sources at $x,y$ in both currents. Whenever the free
current has these two sources the connection is automatic, giving
both identities.

In \eqref{eq:sign-difference}, $x$ must connect to the internal
boundary of $\Lambda$ because the plus current connects its two sources
through the ghost. Fix a simple path from $x$ to $y$ independent of
$\Lambda$ and take $\Lambda$ large enough to contain it. On its edges
change the plus multiplicities by $0\mapsto1$, $1\mapsto2$ and
$j\mapsto j-1$ for $j\ge2$. This removes the sources and retains all
occupied edges. Each edge has at most two preimages and its weight
ratio is at least $\min(J_e/2,2/J_e)>0$. Hence for some finite
$C(r,x,y)$ independent of $\Lambda$,
\begin{equation}\label{eq:sign-path}
 0\le g^+_{\Lambda,r}(x,y)-g^0_{\Lambda,r}(x,y)
 \le C(r,x,y)\mathbb P_{\Lambda,r}
       (x\leftrightarrow\partial_{\rm in}\Lambda).
\end{equation}
We will use this estimate at fixed $r$ and never integrate its constant.

\paragraph{The stationary union.}
For fixed $r$ the occupied-edge law has a limit $\mathbb P_r$.
Indeed, for a finite set of internal edges $F$ the probability that
all are vacant equals
\[
   \prod_{b=0,+}
    \left\langle \exp\left(-\sum_{e=ij\in F}J_e\sigma_i\sigma_j\right)
    \right\rangle^b_{\Lambda,r},
\]
by setting their couplings to zero in both partition functions.
These probabilities converge and determine all cylinder probabilities
by inclusion-exclusion. Thus $\mathbb P_r$ is covariant and the law
$\int\mathbb P_r\,d\nu(r)$ is stationary. First testing connections
inside fixed boxes in \eqref{eq:sign-switch}, then increasing them,
gives $\mathbb P_r(x\leftrightarrow y)\le g^0_r(x,y)$.

Opening any fixed finite set $F$ of internal edges sends
$\mathbb P_r$ to a law absolutely continuous with respect to
$\mathbb P_r$. In finite volume add two units to the plus current on
each edge of $F$ vacant in the union. The weight ratio is at least
$\prod_{e\in F}\min(1,J_e^2/2)$ and the multiplicity at most $2^{|F|}$.
The domination passes first to cylinder events and then to all events.
Write $\overline{\mathbb P}=\int\mathbb P_r\,d\nu(r)$ and
let $O_F$ open all edges in $F$. If $\overline{\mathbb P}(N)=0$,
then $\mathbb P_r(N)=0$ for almost every $r$. For each such $r$,
$\mathbb P_r(O_F^{-1}N)=0$, and integrating gives
$\overline{\mathbb P}(O_F^{-1}N)=0$.

We prove uniqueness of the infinite cluster for the stationary
law $\overline{\mathbb P}$ itself. It need not be ergodic.
Fix a translation-invariant event $A$ of the edge configuration.
Choose cylinder functions $0\le f_j\le1$ with
$\overline{\mathbb E}|f_j-\mathbf1_A|\le 2^{-j}$. The average
$a_j$ of the translates of $f_j$ over any cube has the same
error bound by the triangle inequality and stationarity.
Take the cube so large that at most a fraction $1/j$ of
these translates have supports intersecting $B_j$. Then
$a_j\to\mathbf1_A$ almost surely by summability, while
$\limsup_j a_j$ is unchanged by every finite modification.
Absolute continuity gives the same convergence to $\mathbf1_A$
at $O_F\omega$ for almost every $\omega$. Thus
$\mathbf1_A(O_F\omega)=\mathbf1_A(\omega)$ almost surely.

Apply this to the event of exactly $k$ infinite clusters
for each finite $k\ge2$. If it has positive probability,
some fixed box meets two of those clusters with positive
probability on the event. Opening its internal edges merges
them and creates no new infinite cluster, since finitely
many finite clusters have finite union. This contradicts
preservation of the event.

If infinitely many clusters occurred with positive probability,
opening a fixed box meeting three of them would give a positive
probability of an internally connected box whose deletion leaves at
least three infinite components of its cluster. Tile by disjoint
translates of such a box. Inside $B_L$ contract each such successful
box strictly in the interior to one vertex. In each occupied
component take a spanning tree and retain its minimal subtree joining
the sites on the internal boundary of $B_L$. A component missing the
boundary can be discarded. Each contracted vertex has degree at
least three in the retained tree. Its deletion separates three paths
to the boundary, and contracting
other internally connected boxes cannot join them. Thus the number
of successful boxes is at most $|\partial_{\rm in} B_L|$ by the tree
degree sum. Its expectation by stationarity would grow proportionally
to $|B_L|$, a contradiction.

\paragraph{Elimination of order.}
Write $\mathbb E$ for joint expectation over the environment and
its occupied edges, and $I_x$ for the indicator that $x$ lies in an
infinite cluster. By uniqueness, stationarity and Jensen's inequality,
\begin{align*}
   \big(\mathbb E[r_0 I_0]\big)^2
   &\le \mathbb E\left[\left(|B_L|^{-1}
          \sum_{x\in B_L}r_x I_x\right)^2\right]\\
   &\le |B_L|^{-2}\sum_{x,y\in B_L}\int r_xr_y\,g_r^0(x,y)\,d\nu(r).
\end{align*}
By \eqref{eq:sign-free} this tends to zero. Since $r_0>0$ almost surely,
$\int\mathbb P_r(I_0=1)\,d\nu=0$. By stationarity and
countability there is one set of full $\nu$ measure on which
$\mathbb P_r(I_x=1)=0$ for every $x$.

Fix such an $r$ and distinct $x,y$. For every fixed $l$ and
all sufficiently large $\Lambda$, the event on the right of
\eqref{eq:sign-path} requires an internal connection from $x$
to the inner boundary of $x+B_l$. This last test is a cylinder.
Passing to the limit in $\Lambda$ at fixed $l$ gives
\[
 0\le g^+_r(x,y)-g^0_r(x,y)
 \le C(r,x,y)\mathbb P_r(x\leftrightarrow
                            \partial_{\rm in}(x+B_l)).
\]
Now let $l$ grow. The probability decreases to zero and
the constant is fixed and finite. Thus the correlations agree
pointwise on the stated full-measure set. No estimate of the
integral of $C(r,x,y)$ is needed.
By positive association in the plus
state, $m_r^+(x)m_r^+(y)\le g_r^+(x,y)$. Applying the same square
average to $r_x m_r^+(x)$ gives $\int r_0m_r^+(0)\,d\nu=0$.
Nonnegativity and stationarity give the conclusion at every site.

The plus and minus states then agree by ordered coupling and equality
of their one-site means. Every Gibbs state lies between them. Moreover
the plus magnetization is increasing in all couplings by the
finite-volume Griffiths inequalities with plus boundary and passage
to the limit. The zero-magnetization property therefore passes to
every coordinatewise smaller environment. Disintegrating the second
spin state as at the beginning of this section proves the last claim.
\end{proof}
\section{Uniqueness among stationary states}\label{sec:stationary}

\begin{theorem}\label{thm:stationary}
Suppose the periodic limit in Proposition~\ref{prop:signs} exists
along some sequence with the stated vanishing second moment of the
block average. Then at $\beta$ there is exactly one
translation-invariant Gibbs state. It is invariant under $O(n)$.
\end{theorem}

\begin{proof}
The limit $\mu$ is a Gibbs state by continuity of the finite-range
specification and is invariant under $O(n)$. The configuration space is a compact
metric product with a countable determining class of cylinders.
Use the measurable ergodic decomposition for the countable
translation action, that is, the regular conditional law given
the invariant sigma field modulo null sets. Almost every component of any
stationary Gibbs state is again Gibbs. Indeed every invariant event agrees
almost surely with an event measurable outside any fixed finite box,
by approximation by translates of cylinder functions. Thus one may
condition the Gibbs identities on the invariant sigma field, using
countably many cylinder tests from a determining class.

\paragraph{Transferring the sign conclusion.}
Fix one axis $u$ for $\mu$. The expectation of $(S_0\cdot u)^2$ is
$1/n$. Hence a positive measure of its ergodic components have
expectation at least $1/n$. Almost all components give full measure
to the amplitude environments with vanishing plus magnetization
along this axis, by Proposition~\ref{prop:signs}. Choose a component
with both properties.

Let $\eta$ be any ergodic stationary Gibbs state and put
$M=\eta(S_0 S_0^{\mathsf T})$. For each unit vector $v$ with
$v^{\mathsf T}Mv\le1/n$, Proposition~\ref{prop:sorting} couples
the amplitudes of $\eta$ along $v$ below those of the chosen
component along $u$. The sign specification for $\eta$ along $v$
therefore has a unique Gibbs measure for almost every amplitude
field. Even conditional on all the transverse spins, the signs obey
this specification. Its unique measure is invariant under global
sign reversal. This proves invariance of $\eta$ under reflection in
$v^\perp$.

If $M\ne I/n$, its trace one gives a nonempty open set of such
directions. Take a normal $v$ in that set and any unit vector $w$
orthogonal to it. Products of the reflections with normals $v$ and
$v\cos t+w\sin t$ give all sufficiently small rotations in their
plane. By iteration they give every angle. These rotations send
$v$ to every unit vector, which by invariance forces $M=I/n$,
a contradiction. Thus all directions qualify. In particular $\eta$
is invariant under every reflection, and every fixed coordinate
has almost surely a unique conditional sign measure. By
Proposition~\ref{prop:sorting} any two ergodic stationary states
have identical laws of the first absolute coordinate field.

\paragraph{Joint absolute coordinates.}
For $n=2$ the first absolute coordinate determines the second.
For $n=3$ write
\[
 r_x=|S_x^1|,\qquad q_x=\sqrt{1-r_x^2},\qquad t_x=|S_x^2|/q_x .
\]
We compare two ergodic stationary states with their common $r$ law.
It suffices to couple the restrictions to each finite cube $\Lambda$
with identical $r$ there. Conditional on $r$ in the cube, the free
law of $t$ has the form in Section~\ref{sec:sorting} for two-component
spins, with coupling $\beta q_iq_j$ on edge $ij$. Indeed the first
coordinate signs integrate out with a factor independent of $t$,
and the remaining directions have uniform circle prior. Denote this
conditional law by $F_{\Lambda,r}$. Each state's conditional law
of $t$ given $r$ in $\Lambda$ has density relative to $F_{\Lambda,r}$
between $\exp(-4\beta|\partial_E\Lambda|)$ and
$\exp(4\beta|\partial_E\Lambda|)$. To see this, divide its joint
$(r,t)$ density relative to the free law by its marginal density
ratio for $r$, both bounded as in Proposition~\ref{prop:sorting}.

Apply Lemma~\ref{lem:quantiles} conditionally, using the common
circle amplitude prior. The coupling is measurable in $r$ by the
conditional distribution functions and their generalized inverses.
Call the two samples $T,T'$, let $A=(T-T')_+$ and $B=(T'-T)_+$.
On a cycle $i+C_z$ where $q_x,T_x,T'_x>a>0$ at every vertex, the
strict derivative estimate of Lemma~\ref{lem:strict-amplitude}
is uniform in the environment. The sign couplings along the cycle
are at least $\beta a^4$, their relevant first derivatives at
least $\beta a^3$, and all edge couplings at most $\beta$. Outside
the cycle the mixed derivatives remain nonnegative. At each fixed $r$ the proof of
Proposition~\ref{prop:sorting} applies with product circle
amplitude prior and reference $F_{\Lambda,r}$. The two log
normalizers cancel before integration. The two original
conditional entropies sum to at most $8\beta|\partial_E\Lambda|$.
Integration in $r$ now gives
\[
 \sum_{i:\ i+C_z\subseteq\Lambda}
   \mathbb E\!\left[A_i B_{i+z}
   {\bf1}_{\{\min_{x\in i+C_z}\min(q_x,T_x,T'_x)>a\}}\right]
       \le C(z,a,\beta,d)|\partial_E\Lambda|.
\]
Extend the joint restrictions by conditional sampling outside,
average over translations and take a subsequential limit in the
compact product of the $(r,t)$ coordinates in both copies. The
two $r$ fields agree everywhere in the limit. The displayed
bound excludes opposite strict inequalities as before, since all
three quantities inside the minimum are positive almost surely.
Ergodicity again gives a coupling with deterministic order on
$T,T'$. Since both expectations of $q_0^2 T_0^2$ and
$q_0^2 (T'_0)^2$ are $1/3$ and $q_0>0$ almost surely, equality holds
at the origin and hence everywhere. This proves equality in law of
all absolute coordinates jointly.

\paragraph{Reconstructing the spins.}
Given all absolute coordinates and the signs of the other
coordinates, the signs of coordinate $j$ have the unique Ising
law determined by $|S^j|$. In particular this kernel does not
depend on the other signs. Successive conditioning therefore gives
the product of these kernels given the absolute coordinates.
The joint spin laws coincide. Ergodic decomposition proves the
assertion for all stationary Gibbs states.
\end{proof}

\section{Conclusion of the continuity argument}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $0<\beta\le\beta_c$, Lemma~\ref{lem:frombelow} supplies the
hypotheses of Theorem~\ref{thm:stationary}. This proves uniqueness
among stationary Gibbs states. Their common law has zero vector mean.
By Lemma~\ref{lem:pressure}, $m(\beta)=0$ throughout that interval,
and upper semicontinuity and nonnegativity give the claimed continuity.
The spectral density in Lemma~\ref{lem:frombelow} is integrable,
so the Riemann--Lebesgue lemma gives the pointwise decay. At
$\beta=0$ the product measure gives all the conclusions directly.
\end{proof}

\section{Nonconstant boundary data}\label{sec:caps}

We give a spatially uniform consequence in a class of boundary
conditions. The restriction in the three-component case concerns
the whole boundary, however far away it is.

\begin{theorem}\label{thm:caps}
Let $0<\beta\le\beta_c$ and exhaust $\mathbb Z^d$ by cubes.
For $n=2$ suppose the exterior vectors coupled to each cube lie
in a closed semicircle. For $n=3$ suppose they lie in the intersection
of two closed hemispheres with unit normals $u_1,u_2$ satisfying
$|u_1\cdot u_2|\le 1-\delta$ for some fixed $\delta>0$.
The normals may depend on the cube. Then the spin laws converge
locally to $\mu_\beta$ uniformly over these choices. This includes
every fixed cap of angular radius strictly smaller than $\pi/2$.
\end{theorem}

\paragraph{Aligned limits.}
We use the following elementary comparisons. With all exterior spins
equal to $v$, the law of $a_i=|v\cdot S_i|$ decreases stochastically
as the domain grows. Indeed, start with free spins in the larger domain,
add positive fields along $v$ on the outer boundary sites controlling
its exterior condition, then send additional such fields to infinity
on the sites just outside the smaller domain. The statement also
holds if either layer of pinned sites meets the existing exterior,
by keeping all already pinned spins fixed. Increasing the fields
increases the amplitude law because the derivative of the log density in
a field at $i$ is $a_i$ times the conditional sign mean, increasing
in all amplitudes by Ising correlation inequalities with positive
fields. These inequalities follow by representing the field by bonds
to a common ghost. The density is log-supermodular by the calculation
of Lemma~\ref{lem:strict-amplitude}, including the ghost. Thus the
claim follows from the FKG inequality. To recall why positive
log-supermodular densities here imply association, condition on
one coordinate. The remaining law is associated by induction,
and raising the conditioned coordinate multiplies its density
by an increasing function up to normalization. Conditional
expectations of increasing tests are therefore increasing.
Use total covariance and the one-variable inequality. The
same argument applies to the finite sign laws with arbitrary
fields. This comparison applies also
to inhomogeneous nonnegative couplings.

For constant couplings the limiting amplitude law is stationary
by exhaustion. To see that it is the projection of $\mu_\beta$,
approximate the limit on each fixed finite set by the aligned law in
growing cubes averaged over translations to interior sites.
Except for a vanishing fraction of sites, its increasing continuous
local tests lie between the limit and the aligned expectation in
any fixed smaller centered cube. The averaged spin laws have stationary
Gibbs subsequential limits, hence converge to $\mu_\beta$.
Increasing monomials determine the amplitude law. The sign
specification for this limiting amplitude has zero plus mean by
Proposition~\ref{prop:signs}. In particular every subsequential
aligned limit has the stationary law for the signed $v$ projection.
We shall also need the other projections of the aligned limit.

For plane spins with arbitrary prescribed boundary angles $\alpha$,
each Fourier moment is bounded in modulus by its value with aligned
zero boundary. Indeed use $\phi-\psi$ as the reference angles and
$\phi+\psi$ as the given angles, taking both exterior fields of
angles to be $\alpha/2$. For an oriented
edge $e$, let $a_e(\phi)$ denote its angle increment, with
exterior values $\alpha/2$, and similarly for $\psi$.
On a crossing to an exterior site of angle $\alpha_j$ the
two original increments are $(\phi_i-\alpha_j/2)\pm
(\psi_i-\alpha_j/2)$. For lists $m=(m_e)$ of nonnegative integers put
$C_m(\phi)=\prod_e\cos^{m_e}a_e(\phi)$. The two-copy weight is
\[
 \prod_e \exp(2J_e\cos a_e(\phi)\cos a_e(\psi))
  =\sum_{m\ge0}\left(\prod_e\frac{(2J_e)^{m_e}}{m_e!}\right)
                   C_m(\phi)C_m(\psi).
\]
The two
interior integrations are independent uniform angle integrals
before weighting, by the Haar argument of
Lemma~\ref{lem:strict-amplitude}. For integer charges $k$ and
real $t$ use
\[
 \cos(k\cdot(\phi-\psi))-\cos(k\cdot(\phi+\psi)+t)
 =2\sin(k\cdot\phi+t/2)\sin(k\cdot\psi+t/2).
\]
After multiplying by the product of the two normalizers, the
difference of the corresponding expectations is therefore a
sum with the displayed coefficients of
$2(\int C_m(\phi)\sin(k\cdot\phi+t/2)\,d\phi)^2$. Absolute
convergence follows from the finite product of exponential
series. Maximize the second expectation over $t$.

For aligned zero boundary, differentiating the cosine moment
in $J_f$ gives its covariance with the edge cosine. In the
two-copy covariance formula the differences, taken
in the order $\phi+\psi$ minus $\phi-\psi$, are
$-2\sin(k\cdot\phi)\sin(k\cdot\psi)$ and
$-2\sin a_f(\phi)\sin a_f(\psi)$, now with zero exterior on
both sheets. This gives the same sum of squares with integrand
$C_m(\phi)\sin(k\cdot\phi)\sin a_f(\phi)$ and a positive
normalization. Thus the moments increase with the couplings.
They are nonnegative by expanding the exponential
in characters. They decrease under domain enlargement by conditioning.
Free moments increase under enlargement by the covariance argument.
Both limits for homogeneous couplings are stationary Gibbs states
(the sine moments vanish), and hence coincide at $\beta\le\beta_c$
for the two-component model. In particular every Gibbs state of
that model is invariant under simultaneous rotations, since the reference
moments of nonzero total charge vanish.

For three-component spins with aligned boundary $v$, conditional on
$a$ the transverse angles have a free planar law with bonds
$\beta\sqrt{1-a_i^2}\sqrt{1-a_j^2}$. Its moments of integer charges
are nonnegative, increasing in the bonds, and increasing in the
domain. Consequently the expectation of the product of such a
conditional cosine moment and any nonnegative decreasing continuous
cylinder function of $a$ increases along the aligned exhaustion. These tests
determine the joint limit of $a$ and the angles, by taking linear
combinations of monomials in $1-a_i$ and using reflection for sines.
This joint limit is stationary. Given $a$ and the angles, the sign law
is the unique law above, so the full aligned limit is stationary and
equals $\mu_\beta$. The angles are well defined in every limit by
one-site absolute continuity.

\paragraph{One hemisphere.}
Fix $u$ and suppose the boundary has nonnegative $u$ component.
Write $r_i=|u\cdot S_i|$, $q_i=\sqrt{1-r_i^2}$. For any unit
$v\perp u$, the $q$ law is stochastically dominated by that with
all boundary spins equal to $v$. To check this, compare the two
densities in the $q$ variables after summing over signs and transverse
directions. The sign factor relative to the reference is the ratio
of an Ising partition function with nonnegative longitudinal fields
to the same partition function without fields. It is increasing in
$r$, hence decreasing in $q$. For the transverse factor, the log
derivative in $q_i$ is a sum of internal bond expectations times
$\beta q_j$ and exterior projections times $\beta$ times the
exterior transverse lengths. Each term is bounded above by the
corresponding aligned value. For planar directions use the Fourier
comparison just proved, followed by increasing exterior lengths to
one. For signs use the doubled-sign argument below. In a crossing
term apply the one-spin bound with the absolute value of the
total field at each site. This field is bounded by the sum of
the individual absolute fields, which only increases on aligning
all terminal signs and raising their lengths to one.
Thus the density ratio is decreasing
in $q$, and the reference $q$ law is positively associated by the
two partition functions argument. Indeed the aligned exterior in
the plane can be represented by one common ghost spin, whose angle
may be integrated out by simultaneous rotation. This puts its
couplings within the planar covariance calculation.
For the sign comparison take copies $\sigma,\tau$ with
fields $|h_i|,h_i$ respectively. Write
$X_i=(\sigma_i+\tau_i)/2$, $Y_i=(\sigma_i-\tau_i)/2$.
Exactly one of these is a sign and the other vanishes. Given
which type is occupied at each site, the exponent becomes
\[
 2\sum_{ij}J_{ij}(X_iX_j+Y_iY_j)
 +\sum_i\big[(|h_i|+h_i) X_i+(|h_i|-h_i) Y_i\big].
\]
The reference signs on occupied sites are independent and fair.
All interaction and field coefficients are nonnegative. For
every set $B$ both $\prod_{i\in B}(X_i+Y_i)\pm
\prod_{i\in B}(X_i-Y_i)$ have nonnegative coefficients
after expansion. Integrating against the expanded weight leaves
nonnegative expectations by parity. Hence
$|\langle\tau_B\rangle_h|\le\langle\sigma_B\rangle_{|h|}$.
This gives the required comparison for internal and terminal
edges.

To see the direction of the stochastic order explicitly, call
the aligned transverse reference density $P(q)$ and the
hemisphere density $Q(q)$, both normalized relative to the same
product prior. The sign and transverse comparisons give
$\partial_i\log(Q/P)\le0$ in the open cube. Both densities
extend positively and continuously to its closure. For increasing
bounded $f$, association gives
$\mathbb E_Q f=\mathbb E_P[f\,Q/P]\le\mathbb E_P f$.
The change back to $r$ reverses each coordinate.

In particular any subsequential limit $\eta$ satisfies
\begin{equation}\label{eq:caporder}
 \mathcal L_\eta(|u\cdot S|)\ \ge_{\rm st}\
 \mathcal L_{\mu_\beta}(|u\cdot S|).
\end{equation}
For $n=2$ rotation invariance gives equal second moments and hence
equal amplitude laws. Both absolute coordinates are determined,
and both sign kernels are unique. This proves the planar assertion
after passing to a convergent subsequence of boundary normals and
rotating them to their limiting normal.

For $n=3$ a single closed hemisphere already implies invariance of
every limit under rotations about its normal. To prove this, take
orthonormal $v,w$ in $u^\perp$ and write
$v\cdot S_j+i\,w\cdot S_j=q_j e^{i\theta_j}$.
For any finite integer profile $k$ with $\sum_j k_j\ne0$, test
\[
       B\big((u\cdot S_j)_j\big)
       \prod_{j:k_j\ne0} q_j^{|k_j|} e^{ik_j\theta_j}
\]
with $B$ a continuous cylinder function bounded by one in modulus.
Condition on the signed longitudinal components. By planar Fourier
comparison the absolute conditional mean is bounded by the product
of the indicated powers of $q$ times the aligned transverse moment
with exterior lengths one. This bound is nonnegative and increasing
in $q$. By stochastic domination its mean is at most the expectation
of the same test with $B=1$ in the full system with boundary $v$.
This tends to zero by the aligned limit and rotation invariance of
$\mu_\beta$. The tests extend continuously through $q_j=0$.
By taking extra powers of $q_j^2$ into $B$, the conclusion covers
every spin polynomial of nonzero rotational charge. Polynomials
determine the finite-dimensional distributions.

Pass to a subsequence on which both normals converge. The comparison
applies to either limiting normal by infinitesimal global rotations
aligning the corresponding normals before taking limits. Rotations
about two nonparallel axes generate a dense subgroup of $SO(3)$.
Indeed their infinitesimal generators and their bracket span the
three-dimensional Lie algebra. Thus each absolute projection has
second moment $1/3$ at every site. In \eqref{eq:caporder} the ordered
fields are then identical in any ordered coupling. Rotating gives
the reference law for every absolute coordinate field under $\eta$,
with a unique sign kernel.

\paragraph{Joint law in the three-component case.}
We supply the extra step since equality of the individual field laws
alone need not determine their joint law. Fix orthogonal coordinates,
condition on $r=|S^1|$ and use the remaining plane with bonds
$K_{ij}=\beta q_iq_j$, $q_i=\sqrt{1-r_i^2}$. Write $t_i=|S_i^2|/q_i$.
For almost every common $r$, in both states the conditional law of $t$
lies between the planar amplitude limits with exterior $t=0$ and $t=1$.

Here are details of this sandwich. For either state the sign systems
of the second and third coordinates given all amplitudes are independent
and unique almost surely. Resampling one $t_i$ modifies only incident
sign couplings. If the value changes from $s$ to $s'$, the ratio
of the one-site conditional densities relative to the circle amplitude
prior is the expectation of
\[
 \exp\left\{\sum_{j\sim i} K_{ij}
 \left[(s'-s)t_j\sigma_i^2\sigma_j^2+
 (\sqrt{1-(s')^2}-\sqrt{1-s^2})\sqrt{1-t_j^2}\sigma_i^3\sigma_j^3
 \right]\right\}
\]
in the conditional sign law at $s$. Superscripts here index signs.
This follows by the finite-site Gibbs identity, keeping all signs fixed
before integrating. Finite changes of the bonds preserve uniqueness
by the bounded positive change of density with the inverse change
as its inverse. Thus this ratio is also the limit from free signs
in growing boxes at the full fixed amplitudes. For $s'>s$ each
finite-box ratio increases in the other amplitudes $t$ by
log-supermodularity. Fix a cube $D$ containing $i$ and work in a larger
free box containing its neighbors. Put $t=1$ outside $D$
for an upper bound. This deletes all third-coordinate
crossings. Add a positive field of strength $H$ at every
second-coordinate sign outside $D$. The log partition ratio
for the increase from $s$ to $s'$ has derivative in $H$
equal to the sum of the outside sign means at $s'$ minus
the corresponding sum at $s$. This is nonnegative, because
the second-coordinate couplings only increase and the fields
are nonnegative. Send $H$ to infinity. Spin factors outside
$D$ then cancel from the ratio and leave the second signs
pinned positive with crossing strengths using the actual
$q_j$. For a lower bound put $t=0$ outside $D$. This deletes
all second-coordinate crossings. Now add the fields to
the third signs. The third-coordinate couplings decrease
as $s$ increases, so the same derivative is nonpositive.
The two extreme ratios after pinning are independent of
the larger box and hence bound the infinite-volume ratio.
These are the single-site likelihood ratio bounds for
the two claimed planar boundary laws. Denote their single-site
kernels by $L_i,U_i$ and the middle kernel by $P_i$, at fixed $r$
and a fixed middle exterior. Here changing only $t_i$ compares
conditional densities for almost every pair of prior values.
Indeed the finite-site Gibbs identity gives a strictly positive
density for $t_i$ given the rest, so disintegration and Fubini
permit the preceding calculation for almost every starting
value and almost every proposed value. Both bounding kernels are attractive
by the same log-supermodularity calculation with a ghost.
The likelihood ratios imply the one-site stochastic inequalities
at equal data by the one-variable covariance inequality.
Only the two bounding kernels need be increasing in the other
coordinates. Thus
for $\ell\le t\le h$ inside the cube,
\[
 L_i(\ell)\le_{\rm st} L_i(t)\le_{\rm st} P_i(t)
       \le_{\rm st} U_i(t)\le_{\rm st} U_i(h).
\]
Start at the zero field of amplitudes, the conditional equilibrium
field and the all-one field respectively, and update by common quantiles.
The two outside chains converge by uniform positivity relative to
the product prior in a full sweep. The middle kernels are needed
only almost surely, since that chain starts in equilibrium.
Increase the cube to obtain the limiting bounds.

Finally let $b_D(q)$ be the second angular harmonic at a fixed site
$i$ for the planar model in a cube $D$ with interior bonds $K$,
exterior lengths one and boundary direction along coordinate two.
It is nonnegative, increases in the interior $q$ and decreases as
$D$ grows. It bounds the corresponding harmonic with actual exterior
lengths $q_j$. By the hemisphere comparison, its expectation times
$q_i^2$ in the common $q$ law is bounded by the expectation with
full spins in $D$ pinned along coordinate two. To check this,
start from the full aligned law in larger boxes with that boundary.
In that exhaustion the $q$ density is the
product of a free longitudinal sign partition function and an aligned
transverse plane partition function. Pinning additional transverse
spins of length one along coordinate two by taking fields to infinity
increases this law in $q$, by the planar covariance inequalities.
In detail, let $U_D$ be the upper planar amplitude law using actual
lengths $q_j$ outside, let $\nu$ be the common $r$ law and let
$A_D$ denote the full system with exterior along coordinate two.
We have just proved
\begin{align*}
 0 &\le\int q_i^2\big(2 U_D(t_i^2)-1\big)\,d\nu
 \le\int q_i^2 b_D(q)\,d\nu\\
 &\le A_D\big((S_i^2)^2-(S_i^3)^2\big)\longrightarrow0 .
\end{align*}
By bounded convergence and $q_i>0$ the upper limiting law has conditional second moment
$1/2$ at each site for almost every $r$, and so does the lower by
interchanging axes. Stochastic order forces equality. This identifies
the joint amplitudes and the unique sign kernels reconstruct the spins.
For uniformity, failure for a continuous cylinder test gives a
sequence of counterexamples with a fixed discrepancy. Extract a
convergent pair of normals and a subsequential local limit.
The closed constraint $|u_1\cdot u_2|\le 1-\delta$ keeps the
limiting axes nonparallel. Each rotation aligning one normal
with its limit can be chosen to tend to the identity, so both
arguments apply to the very same limit. The identification above
contradicts the discrepancy. The one-normal case uses the same
compactness argument.
\section{A test for arbitrary Gibbs states}\label{sec:axes}

Fix $0<\beta\le\beta_c$. For a Gibbs state $\eta$ call an axis $u$
regular if for $\eta$-almost every configuration the zero-field
Ising specification with couplings $\beta|u\cdot S_i||u\cdot S_j|$
has a unique Gibbs state. Equivalently its plus magnetizations are
zero. This is a property of the absolute projections, even when
the spin law is not stationary.

\begin{theorem}\label{thm:axes}
For the XY model, one regular axis implies $\eta=\mu_\beta$.
For the Heisenberg model, two nonparallel regular axes suffice.
In both models $\mu_\beta$ is extremal among all Gibbs states.
\end{theorem}

\begin{proof}
Take a regular axis $u$ and decompose the spin into
$r_i\sigma_i u+q_i\omega_i$ where $q_i=\sqrt{1-r_i^2}$ and
$\omega_i$ is a transverse unit spin. Given $q$, the signs are
independent of the transverse field by uniqueness. The transverse
conditional law is Gibbs with bonds $\beta q_i q_j$.
We claim that on every finite cube $D$, the $q$ law is
stochastically below the corresponding law with all exterior
spins aligned along a transverse axis $v$.

Consider the conditional density for $q_i$ given all other $q$,
relative to its single-site prior. As in Section~\ref{sec:caps},
its ratio at $s'>s$ is an expectation at $s$ of the exponential
of the change in incident interactions. It factors between the
two conditional systems.
\begin{enumerate}
\item The sign factor is bounded above by the sign partition ratio
in $D$ with free boundary. Indeed, for the actual sign law take the
limit of free signs in larger boxes at $s$, using uniqueness.
For $i$ interior to $D$, the changed couplings all decrease,
so their partition ratio only increases on deleting all bonds
crossing out of $D$, by the sign covariance inequality. For
$i$ on the boundary of $D$, first omit the change on the crossing
bonds in each larger free box. That increases the numerator because
each bond expectation is nonnegative. Now delete the crossing
bonds in both numerator and denominator as before.
\item The transverse factor is at most the ratio with transverse
unit boundary $v$ on $D$. Condition on the transverse spins
outside $D$ at $s$. This gives a finite partition ratio, increasing
the strengths on bonds incident to $i$. At every intermediate
strength the internal edge expectations are bounded above by their
aligned values by the planar or sign comparison. For a crossing
edge out of $i$ the derivative has in addition the actual exterior
length, bounded by one. Each aligned upper bound increases when
all exterior lengths are set to one. Integrate the log derivative
and then average over the conditioning.
\end{enumerate}
The two upper factors together are exactly the one-site density
ratio for the full transverse boundary $v$. Its amplitude kernel is
attractive by the ghost calculation. The single-site coupling argument
of Section~\ref{sec:caps} proves the claim, fixing the exterior $q$
and sampling the middle chain in its conditional equilibrium. The
ratio comparison is needed only almost everywhere. The conditional
one-site density is positive and absolutely continuous relative
to the prior, so almost sure sign uniqueness suffices.

It follows on increasing $D$ that \eqref{eq:caporder} holds for this
axis. Moreover, in three components $\eta$ is invariant under rotations
about $u$. Indeed use the charged polynomial tests of
Section~\ref{sec:caps}. Condition inside $D$ on the longitudinal
components and the transverse exterior. The absolute expectation
is bounded using aligned transverse boundary and exterior lengths
one. The resulting increasing function of $q$ in $D$ is controlled
by the finite-cube order just proved, so again its mean tends to zero.
For two nonparallel axes this yields full rotational symmetry.
For two-component spins this symmetry holds already without any
regularity assumption. In either case equality follows in
\eqref{eq:caporder} and by rotation all absolute projections have
their reference laws. The reconstruction in Section~\ref{sec:caps}
uses only this last fact and the Gibbs property, giving $\eta=\mu_\beta$.

For extremality, a component in any nontrivial two-term convex
decomposition of $\mu_\beta$ into Gibbs states is absolutely continuous
with respect to it. The full-measure conclusion of
Proposition~\ref{prop:signs} passes to that component for each of
two fixed orthogonal axes. The preceding assertion identifies
the component with $\mu_\beta$.
\end{proof}
\begin{corollary}\label{cor:cost}
Let $0<\beta\le\beta_c$. The convergence in Theorem~\ref{thm:caps}
still holds if the exterior spins $b_j$ admit comparison spins $c_j$
as in that theorem with
\[
  \sup_\Lambda\sum_{i\in\Lambda}
       \left|\sum_{j\notin\Lambda:\,j\sim i}(b_j-c_j)\right|<\infty .
\]
In particular one may change a bounded number of exterior spins
arbitrarily. More generally it suffices that the relative entropy
of the interior spin law on $\Lambda$ with exterior $b$ with
respect to that with exterior $c$ stay bounded. These conclusions
are uniform for fixed bounds and, in three components, fixed
separation of the two normals.
\end{corollary}

\begin{proof}
A bound $C$ in the display changes the exponent by at most $\beta C$
uniformly, hence costs at most $2\beta C$ in relative entropy.
For the general assertion let $P_\Lambda,Q_\Lambda$ be the two
laws in the stated order and take a subsequential local limit
$\eta$ of $P_\Lambda$. For every continuous real cylinder function $f$,
Jensen's inequality and Theorem~\ref{thm:caps} give
\[
 \eta(f)-\log\mu_\beta(e^f)
 \le \liminf_\Lambda D(P_\Lambda\Vert Q_\Lambda)
\]
along that subsequence. This implies $\eta\ll\mu_\beta$. Indeed
continuous cylinder functions are uniformly dense in continuous
functions on the compact product. For a compact $\mu_\beta$-null set
take $f$ equal to $t$ there and zero outside an open neighborhood of
$\mu_\beta$-measure at most $e^{-t}$, with $0\le f\le t$.
Let $t$ tend to infinity and use inner regularity.

The limit $\eta$ is Gibbs by continuity of the finite-set kernels.
By absolute continuity it inherits the regularity of any two fixed
orthogonal axes from $\mu_\beta$. Theorem~\ref{thm:axes} gives
$\eta=\mu_\beta$, and compactness yields uniformity.
\end{proof}
\section{A geometric test using the actual spins}\label{sec:fk}

For each fixed axis $u$ use $r_i,\sigma_i,q_i,\omega_i$ as in
Section~\ref{sec:axes}. Given the spins, open edges independently,
with probabilities
\[
       p_{ij}{\bf1}_{\{\sigma_i=\sigma_j\}},
       \qquad p_{ij}=1-\exp(-2\beta r_i r_j).
\]
These are the embedded Ising random-cluster bonds. Each connected
component has a sign, called its color. Write $\mathbb P_{\eta,u}$
for the joint law for a Gibbs state $\eta$. We say that opposite
colors coexist if there are both an infinite positive component
and an infinite negative component.

\begin{theorem}\label{thm:opposite}
Let $0<\beta\le\beta_c$. If coexistence has probability zero for
one axis in the XY model, or for two nonparallel axes in the
Heisenberg model, then $\eta=\mu_\beta$. In particular any other
extremal Gibbs state must exhibit coexistence almost surely for
each fixed axis in the XY case and for each fixed axis with at most
one exception, up to sign, in the Heisenberg case. Yet in both models
\begin{equation}\label{eq:fk-density}
   \lim_{L\to\infty}\sup_{\eta,u,z}
   \frac{1}{|B_L|}\sum_{x\in z+B_L}
            \mathbb P_{\eta,u}(x\leftrightarrow\infty)=0,
\end{equation}
where the supremum is over all Gibbs states at $\beta$, unit vectors
and lattice translates.
\end{theorem}

\begin{proof}
Fix an axis with zero coexistence probability. Given all $q$ and
all transverse directions the signs have an Ising Gibbs law with
couplings $J_{ij}=\beta r_i r_j$, and coexistence still has probability
zero almost surely. We first work with one such conditional law.

\paragraph{Comparison in a finite set of edges.}
Let $D$ be a finite cube and leave its internal edge set $E_D$
unobserved. Reveal all bonds outside $E_D$, including those crossing
the boundary of $D$. This partitions the vertices of $D$ according
to their open connections using only revealed edges. Reveal the
colors of all infinite components in this exterior graph.
Such colors, if present, must agree since the exterior components
are contained in components of the same colors after the remaining
edges are sampled. We do not prescribe any distribution for the
colors at infinity.

To see the conditional rule, first condition on every bond of
$E_D$ being closed. This event has conditional probability at least
$\prod_{e\in E_D}(1-p_e)>0$ even given the signs and exterior bonds.
Every finite exterior component touching $D$ then has an independent
fair color. Indeed the joint weight of the signs and the bonds on
any finite set of edges has edge factors, up to constants,
\[
    (1-p_e){\bf1}_{\{e\ {\rm closed}\}}
   +p_e{\bf1}_{\{e\ {\rm open}\}}{\bf1}_{\{\sigma_i=\sigma_j\}} .
\]
This follows by multiplying the Ising conditional weights by the
bond probabilities. Flipping the signs of one finite component
preserves every factor. Apply this on each event specifying its
finite vertex set and then use the finitely many flips for all
components touching $D$. The flips also preserve the observed
colors at infinity.

Relative to this all-closed event, opening precisely $A\subseteq E_D$
multiplies the weight by $\prod_{e\in A}p_e/(1-p_e)$ times the
indicator of agreement across $A$. After summing the fair colors the
indicator contributes $2^{k(A)-k(\varnothing)}$, where $k(A)$ counts
components of the partition joined by $A$ after identifying all
infinite exterior parts as one vertex if there are any. Indeed one
common prescribed color contributes no factor of two, both before
and after the joining. Thus the interior bonds have the Ising
random-cluster law with this boundary identification. Its single-edge
open probabilities given all other edges are $p_e$ for joined endpoints
and $p_e/(2-p_e)$ otherwise. Hence it dominates the free law on $D$
by ordered single-edge updates. Moreover the sign correlation for two
sites in $D$ equals the corresponding connection probability with
this identification. Distinct unpinned parts have independent fair
colors. In particular it is at least the free Ising correlation in
$D$ and is nonnegative for any pair of sites.

These conclusions apply also after changing finitely many positive
couplings to other positive values and tilting the sign law by
the exponential of the corresponding energy change. The spin law
is then equivalent to the original conditional law. At fixed signs
use common uniform random variables for the bond trials, so only
the altered edges can change.
The existence of an infinite component of either specified color is
unchanged by finitely many changes, since the graph is locally finite.

\paragraph{Applying the one-site comparison.}
In the density ratio for changing $q_i$ from $s$ to $s'>s$ in
$(0,1)$ write the exponential of the interaction change as the
product of the sign and transverse factors. First average the sign
factor conditional on the transverse directions as well as $q$ at
$s$. Its log expectation is obtained by integrating the sign
edge correlations along the decreasing couplings. By the preceding
comparison this is bounded above by the log partition ratio for
free signs in $D$, using nonnegativity for any changed crossing
edge. The bound is independent of the transverse directions.
Now average the transverse factor given $q$ alone. Its conditional
specification is the transverse spin model, so the aligned upper
bound in Section~\ref{sec:axes} applies. This order of conditioning
requires no independence of the two systems. As there, the
one-site density comparison is needed only for almost every
starting value. Thus the same order on $q$ and the same symmetry
conclusions hold. The proof of Theorem~\ref{thm:axes} from the
finite-cube order onward proves the first assertion.

For fixed $u$ the conditional probability of coexistence given the
spins is zero or one by the independent bond tail law. It is a tail
function of the spins since changing finitely many spins changes
only finitely many bond tests and colors. In an extremal Gibbs state
every tail event has probability zero or one, since conditioning
on a nontrivial tail event and on its complement would decompose
the state into two Gibbs states. This proves the assertion for
extremal states, separately for each fixed axis.

\paragraph{Spatial density.}
For $\mu_\beta$ the conditional signs have a unique Gibbs law by
Proposition~\ref{prop:signs} and Theorem~\ref{thm:stationary}.
For each such environment use plus signs outside a growing cube.
In finite volume the probability of connection to the fixed plus
boundary is the plus mean, by the same fair-color calculation.
In particular, for the infinite-volume sign law, the probability
of reaching the boundary of a fixed smaller cube from $x$ is at
most the plus mean in that smaller cube. Apply the finite-volume
wired comparison to its internal edges in the larger plus system,
then take the larger volume to infinity. Here the smaller cube's
boundary vertices are identified, so reaching them is measured
by the plus mean with these vertices pinned. Taking the smaller
cube to infinity gives zero probability of an infinite component
at $x$.

If \eqref{eq:fk-density} failed, take a sequence of the indicated
states and boxes with averages bounded away from zero. Rotate the
axes to one fixed axis and average the translated states over the
boxes. Every subsequential limit is a stationary Gibbs state and
thus equals $\mu_\beta$. For any fixed distance the probability
of an open connection to that distance is a continuous local
expectation, since the opening probability is
$1-\exp(-2\beta\max\{0,(S_i\cdot u)(S_j\cdot u)\})$.
It would stay bounded away from zero in the limit at every distance,
contradicting absence of infinite components under $\mu_\beta$.
\end{proof}
\section{Contacts between the two colors}\label{sec:contacts}

A contact is a nearest-neighbor edge between infinite components
of opposite colors. Such an edge is necessarily closed. We first
show that finitely many contacts imply spatial separation at every
fixed scale. We then determine the spin law seen from every sequence
of sites escaping to infinity under this hypothesis.

\begin{lemma}\label{lem:separation}
Fix an axis, write $A_+,A_-$ for the unions of the infinite components
of the two colors, and let $N$ be the number of edges from $A_+$ to
$A_-$. For every fixed integer $R\ge1$ there is $C_R<\infty$
depending only on $n,d,\beta,R$ such that
\[
 \mathbb E_{\eta,u}\!\left[
 {\bf1}_{\{N\le M\}}
 \#\{(x,y)\in A_+\times A_-:\ |x-y|_1\le R\}\right]
 \le C_R(M+1)
\]
for every integer $M\ge0$. Thus almost surely, either infinitely
many edges join the two colors at infinity, or their mutual distance
outside growing boxes tends to infinity.
\end{lemma}

\begin{proof}
Each indicated pair yields a simple path of length at most $R$
between opposite infinite components whose internal vertices
belong to finite components. Indeed, shorten a shortest path using
the first visit to $A_-$ and the last preceding visit to $A_+$.
The number of original pairs per resulting path is bounded in terms
of $R,d$. Paths of length one already count contacts.

Fix a longer candidate path $v_0,\ldots,v_k$ from positive to
negative. On the event in question change the spins at
$v_0,\ldots,v_{k-1}$ to independent uniform samples from the cap
$\{s:s\cdot u>1/2\}$. Keep all bonds incident to $v_0$ unchanged
except for the edge to $v_1$. Open the successive edges through
$v_{k-1}$, leaving the last edge to $v_k$ closed. Close all
other edges incident to $v_1,\ldots,v_{k-1}$.
In this instruction any edge to $v_0$ kept unchanged is already
closed unless it is the first edge to be opened. Only finite
components are cut. The two original unions of infinite components
persist, and the newly added infinite-component sites are exactly
the internal vertices of the path. Thus the last edge is now a
contact and there are at most $M+2dR$ contacts in total.

For this fixed path the image of the restricted joint law is
bounded by a constant times the original joint law on the indicated
output event. To see the uniformity, condition on the exterior spins
and all bonds not incident to the changed sites. The spin density
is bounded above and below relative to product surface probability
with constants depending only on $d,\beta,R$. Sum over the bounded
number of old incident bond patterns. Newly forced open edges have
probability at least $1-e^{-\beta/2}$ and closed edges at least
$e^{-2\beta}$. At a retained open edge from $v_0$ to the exterior the
old opening probability is at most twice the new one by concavity of
$1-e^{-t}$ and positivity of both old and new signs at $v_0$.
In fact if the exterior amplitude is $b$, the old probability
is bounded by $1-e^{-2\beta b}$ and the new one is at least
$1-e^{-\beta b}$. Their ratio at $b>0$ is at most two.
At $b=0$ no retained opening is possible. The cap restriction costs a fixed factor per spin.

Finally sum over the candidate paths. Each output configuration
occurs in the indicated output events for at most a constant times
$M+2dR$ paths, by counting paths backwards from their last edges.
This gives the claimed bound. Countability of $R$ and $M$ yields
the almost sure assertion.
\end{proof}

\begin{proposition}\label{prop:farcontacts}
Let $0<\beta\le\beta_c$ and let $\eta$ be any Gibbs state.
Suppose the number of contacts is almost surely finite for one
axis in the XY model or for two nonparallel axes in the Heisenberg
model. Then the law of $(S_{z+x})_{x\in\mathbb Z^d}$ under $\eta$
converges locally to $\mu_\beta$ as $|z|\to\infty$, without averaging
over translates.
\end{proposition}

\begin{proof}
Take any sequence of translates $\eta_j$ with $|z_j|\to\infty$
converging locally to $\xi$. The limit is Gibbs. Fix one of the
specified axes and any finite cube $D$. Lemma~\ref{lem:separation}
and bounded convergence imply
\[
 \mathbb P_{\eta_j,u}
   (D\cap A_+\ne\varnothing,\ D\cap A_-\ne\varnothing)
       \longrightarrow 0 .
\]
We use this estimate only in the approximating states. Existence
of infinite components need not be a continuous event.

Write $Y_i=S_i-(u\cdot S_i)u$ and $Y=(Y_i)_i$, so that
$q_i=|Y_i|$ and $r_i=\sqrt{1-q_i^2}$. For numbers $0<c_e\le1$
equal to one except on a fixed finite set of edges, put
\[
 W_c=\exp\left(\sum_{e=ab}(c_e-1)\beta
                              (u\cdot S_a)(u\cdot S_b)\right).
\]
In the state tilted by $W_c$, conditional on $Y$ the signs have
couplings $c_eJ_e$ with $J_{ab}=\beta r_a r_b$. Sample bonds
with these couplings using the same independent uniform variables
as before. Only deletions can occur, so a site in an infinite
component is still in an infinite component of its color in the
original graph. The change of spin density is bounded uniformly in
$j$. Consequently the displayed probability still tends to zero
under this joint change.

For $x,y\in D$ let $g^0_{D,cJ}(x,y)$ denote the free finite sign
correlation in $D$. For any nonnegative continuous cylinder function
$h$ of $Y$, the comparison in the proof of
Theorem~\ref{thm:opposite} gives
\[
 \eta_j\big[h(Y) W_c
       \big(\sigma_x\sigma_y-g^0_{D,cJ}(x,y)\big)\big]\ge -o(1).
\]
Indeed, expose $Y$, the exterior bonds and their infinite colors
in the tilted system. The comparison holds unless infinite exterior
components of opposite colors both touch $D$. The latter event
implies the one just bounded, and the absolute error costs at most
$2\|h\|_\infty\|W_c\|_\infty$ times its probability under the
normalized tilted law.

The integrand is bounded and continuous outside the null event of
zero longitudinal projections at $x$ or $y$. Passing to the limit
and testing against all such $h$ proves
\[
 \frac{\xi(W_c\sigma_x\sigma_y\mid Y)}{\xi(W_c\mid Y)}
          \ \ge\ g^0_{D,cJ}(x,y)
 \qquad\text{almost surely}.
\]
Use a common conditional sign kernel and first take rational $c_e$.
Countability gives the inequality simultaneously for all such
finite changes, cubes and pairs. Both sides are continuous in the
finitely many multipliers for each fixed environment. The same
inequality therefore holds for arbitrary real multipliers in the
indicated range, including choices depending on $Y$.

In particular it holds along the decrease of the sign couplings
when $q_i$ is raised from $s$ to $s'$ in $(0,1)$. The incident
multipliers decrease from one to
$\sqrt{(1-(s')^2)/(1-s^2)}$. For a crossing edge one may use a
larger cube to get nonnegativity. This is exactly the lower bound
needed for the sign correlations in the one-site density comparison
of Theorem~\ref{thm:opposite}. The remaining transverse comparison
uses just the Gibbs property of $\xi$. Applying the argument on
the specified axis or axes gives $\xi=\mu_\beta$. Compactness
concludes the proof.
\end{proof}

In particular, an extremal Gibbs state with some other local limit
at infinity must have infinitely many contacts almost surely for
each fixed axis in the XY model and for each fixed axis with at
most one exception up to sign in the Heisenberg model. Indeed,
finiteness of the number of contacts is unchanged by finite
modifications of spins and bonds. Removing finitely many edges
cuts off only finitely many finite pieces from the affected
infinite components, and adding finitely many can attach only
finitely many finite components. Thus the same tail argument as
in Theorem~\ref{thm:opposite} applies. This leaves open whether
a different Gibbs state could converge locally to $\mu_\beta$
along every sequence escaping to infinity.

\section{Finitary sampling and translation symmetries}\label{sec:surface}

In this section $0<\beta\le\beta_c$, $\mu=\mu_\beta$ and
$B_R(x)=x+B_R$. For probability measures write
$\|P-Q\|_{\rm TV}=\sup_E |P(E)-Q(E)|$.

\begin{theorem}\label{thm:surface}
Fix an integer $k\ge0$ and a constant $a>0$. Then
\[
 \lim_{R\to\infty}
 \sup_{\eta,A}\frac1{|A|}\sum_{x\in A}
    \big\|\eta_{B_k(x)}-\mu_{B_k(x)}\big\|_{\rm TV}=0 ,
\]
where $A\subseteq B_R$, $|A|\ge aR^{d-1}$, and $\eta$ ranges
over arbitrary mixtures of Gibbs kernels on $B_{4R}$.
In particular a Gibbs state invariant under $d-1$ linearly
independent lattice translations equals $\mu$. This conclusion
still holds if each translation is accompanied by a fixed
orthogonal spin transformation.
\end{theorem}

The proof uses two applications of an entropy estimate. First
we compare samples throughout a box. A single layer with few
discrepancies then gives an entropy bound smaller than the
surface area. This lets us make the second comparison on sets
of the size in the theorem.

\begin{proposition}\label{prop:coding}
The law $\mu$ can be sampled by a translation-equivariant
measurable map of independent identically distributed site
labels. Almost surely the output at each site is determined
exactly by the labels in a finite random neighborhood.
\end{proposition}

\begin{proof}
Use a countable sequence of independent uniforms in $(0,1)$
at each site. We first sample preliminary spins. All stages
use fresh labels.

\paragraph{Two bounds on the first amplitude.}
In each finite cube sample $r_i=|S_i^1|$ with exterior spins
along the first axis for the upper law, and along the second
axis for the lower law. Give each site an independent uniform
priority and an independent uniform quantile. Visit the sites
of the cube in increasing priority order and sample each next
coordinate by its quantile conditional on the preceding values.
Use the same priorities and quantiles in both laws and in
every cube.

The upper samples decrease and the lower samples increase
as the cube grows. We give the conditional comparison behind
this assertion. In the larger cube fix arbitrary amplitudes
outside the smaller cube. For a change of one amplitude
$r_i$ upwards in the smaller cube, with the others fixed,
compare ratios of the two partition factors as in
Section~\ref{sec:caps}.
\begin{enumerate}
\item With upper boundary data, the sign ratio in the larger
cube is at most that in the smaller cube. Condition on the
exterior signs and use the aligned comparison with exterior
amplitudes raised to one, integrating the edge derivatives.
The transverse strengths decrease and the transverse system
is free. Its ratio is also at most the smaller-cube ratio,
since deleting crossing interactions decreases the internal
edge means and the crossing means are nonnegative.
\item With lower data the signs are free. Their ratio is at
least the smaller-cube ratio by deleting crossings. In the
transverse system use the aligned upper bound for the edge
means conditional on exterior directions. The negative change
of strengths gives the lower bound for its partition ratio.
\end{enumerate}
These arguments also place the free law between the two
laws on the same cube. Both bounding laws are attractive
by the mixed derivative calculation with a ghost. Thus if
some amplitudes are fixed inside the smaller cube in the
indicated order, the remaining laws have the same order.
Indeed update the remaining sites by common quantiles and
pass to equilibrium, as in Section~\ref{sec:caps}. The
one-site ratios use only continuous positive finite partition
functions and extend to endpoints. At each common site of
two priority lists, the earlier sites inside the smaller cube
are the same. Condition on all exterior amplitudes in the
larger law and then average over those not yet observed.
The next two quantiles are therefore ordered by induction.

By aligned convergence in Section~\ref{sec:caps}, both limits
have the same law, so the ordered limits coincide almost surely.
The infimum of the upper samples over all cubes containing a
site agrees with this limit along any exhaustion. This choice
makes the rule translation equivariant.

\paragraph{The other components.}
For $n=3$ use the same two bounds with fresh priorities
and quantiles for the relative amplitude $t_i=|S_i^2|/q_i$
at the sampled $r$, where $q_i=\sqrt{1-r_i^2}$. Use the
planar model with strengths $\beta q_iq_j$, also on
crossing edges. The comparisons just given work for these
fixed nonnegative couplings. The last part of
Section~\ref{sec:caps} proves that the two planar amplitude
limits agree for almost every $r$ and give the required
conditional distribution. The last absolute component
is determined in both models. Finally, given all absolute
components, use the same scheme with fresh labels separately
for each coordinate sign, with plus and minus exterior signs.
Here the conditional comparisons follow from the ordered
Ising kernels with the actual amplitudes. The two limits
agree by Proposition~\ref{prop:signs}. Reconstruction in
Section~\ref{sec:stationary} gives preliminary spins of law $\mu$.

For almost every label array, each preliminary spin is confined
to sets of arbitrarily small diameter by finite label data.
For the first amplitudes use the two bounds on increasing
cubes. For the second stage, on a fixed cube the sampled
amplitudes depend continuously on the finitely many first
amplitudes needed, including the exterior neighbors. This
follows from bounded convergence in the finite partition
functions and strict increase of the conditional distribution
functions on the full interval. Take extrema over the preceding
bounds. One can first choose the cube to make the true gap
small and then narrow those input intervals. For signs on a
fixed cube the deciding probabilities are continuous at each
fixed pattern of earlier signs. Almost surely no fresh quantile
equals such a threshold at the true amplitudes, simultaneously
over the countable family of cubes and patterns. Narrowing
the intervals thus determines each of the two finite sign
samples. Eventually the upper and lower signs agree at the
site in question. All these bounds can be tested measurably
by finite searches of increasing radius, taking extrema of
continuous functions on compact intervals.

\paragraph{An exact final sweep.}
Give sites new independent priorities. Greedily color each
site by the first of $2d+1$ colors absent from neighbors
of lower priority. This rule requires only finitely many
labels almost surely, since the probability of a descending
path of length $l$ from a fixed site is at most
$(2d)^l/(l+1)!$. Process colors successively, resampling
all sites of one color from their single-site Gibbs laws.
Conditional on the coloring this preserves $\mu$, since
sites of one color are nonadjacent. For each cylinder only
finitely many updates in that color matter.

At $i$ try independent pairs of a uniform spin $s$ and
a uniform real $u$ in $(0,1)$ until
\[
       u<\exp\left(\beta\sum_{j\sim i}(s\cdot S_j-1)\right).
\]
Here the neighbors have their current values. The accepted
spin has the desired law. Each trial succeeds with probability
at least $e^{-4d\beta}$ and equality has probability zero.
Thus all comparisons for the finitely many trials are decided
by sufficiently accurate preliminary neighbors and the exact
outputs of earlier colors. Dependencies through earlier colors
have bounded depth.

For precision, let $\mathcal F_l(i)$ contain the labels in
$B_l(i)$ and no others. At radius $l$ allow all choices of the
bounding cubes above contained in $B_l(i)$, requiring also
that any inputs on exterior neighbors used in the calculation
are certified there. Require, for each color used, a finite
tree of earlier neighbors with every priority comparison
inside the box, including those needed to determine that
there are no further earlier neighbors. Allow up to $l$ trials
at each resampled site. Require a strict decision throughout
each proposed input interval for each sign or acceptance test
used, including the rejections before the accepted trial.

For any fixed finite list of choices these tests are Borel
in the available labels. On each priority order the successive
amplitude quantiles are Borel in the labels and continuous in
the input amplitudes. Each extremum over a box of intervals
with measurable endpoints is measurable by mapping a fixed
unit cube affinely onto it and using a countable dense subset
of the unit cube. Use the same argument for the acceptance
threshold as a function of the spins, or of enclosing coordinate
intervals. Thus existence of such a certificate is in
$\mathcal F_l(i)$ by a countable union. It persists as $l$
grows. The first successful radius is a stopping time for
this filtration. It is almost surely finite by the finite
dependencies and strict comparisons just proved, without
requiring a uniform radius over sites. Every certificate forces
the same output for all completions in the common invariant
set of full probability. All choices are relative to $i$,
so the resulting map commutes with translations.
\end{proof}

\begin{lemma}\label{lem:label}
Let $p(l)$ be the probability that the certificate radius
at zero exceeds $l$. For a law $\rho$ on spins in a finite
set $D$ with $H=D(\rho\Vert\mu_D)<\infty$, and any integer
$l\ge1$, there is a coupling of $\rho,\mu_D$ with
\[
 \mathbb E\sum_{i\in D}{\bf1}_{\{S_i\ne S'_i\}}
 \le |D|p(l)+(2l+1)^d\sqrt{|D|H/2}.
\]
\end{lemma}
\begin{proof}
Tilt the product law of labels by $(d\rho/d\mu_D)(S_D)$
using Proposition~\ref{prop:coding}. The entropy of this
tilt equals $H$. On the finite union of the $B_l(i)$,
$i\in D$, couple the tilted and product labels sequentially.
At each site maximally couple the tilted conditional law
given its own past with the original one-site law. Equivalently,
draw from the common part of the two distributions with its
full mass and couple the residual distributions independently.
Let $U=\bigcup_{i\in D} B_l(i)$ and write $\gamma$ for
the product label law and $\widetilde\gamma$ for its tilt.
Let $e_j$ be the probability of a label mismatch at $j\in U$.
With $K_j$ the conditional law of the tilted label given its
preceding labels, we have
\[
 \sum_{j\in U}e_j^2
   =\sum_{j\in U}\big(\mathbb E\|K_j-\gamma_j\|_{\rm TV}\big)^2
   \le\tfrac12\sum_{j\in U}\mathbb E D(K_j\Vert\gamma_j)
   =\tfrac12 D(\widetilde\gamma_U\Vert\gamma_U)
   \le H/2.
\]
The inequality uses Jensen and Pinsker. Indeed, projecting
onto any event reduces entropy and binary relative entropy
as a function of the first parameter has second derivative
at least four. The last two steps use the entropy chain rule
and restriction to $U$.
Extend both laws by conditional
sampling. The tilt is absolutely continuous, so a certificate
of radius at most $l$ in the product sample and matching
labels on $B_l(i)$ ensure equal outputs at $i$. Put $V=(2l+1)^d$ and
$w_j=\#\{i\in D:j\in B_l(i)\}$. The sum of the mismatch
probabilities for the outputs is at most
\[
  |D|p(l)+\sum_{j\in U}w_j e_j
   \le |D|p(l)+\left(\sum_{j\in U}w_j^2\right)^{1/2}
                                     \sqrt{H/2}.
\]
Since $w_j\le V$ and $\sum_j w_j=|D|V$, the sum of squares
is at most $|D|V^2$. This proves the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:surface}]
On $B_{4R}$ the entropy of $\eta$ relative to $\mu$ is
$O(R^{d-1})$, by the crossing energy bound for any two
boundary data. Lemma~\ref{lem:label} gives couplings with
$o(R^d)$ expected disagreements, uniformly in $\eta$, by
taking $R$ to infinity at fixed $l$ and then increasing $l$.
Choose a deterministic $j$ between $2R$ and $4R-1$ such that
the layer $B_{j+1}\setminus B_j$ has $o(R^{d-1})$ expected
disagreements. Given that layer, each interior law on $B_j$
is the Gibbs kernel for its respective boundary. For two
fixed layers differing at $m$ sites these kernels have
relative entropy at most $8d\beta m$, bounding both the
interaction change and its log normalizer. Joint convexity
over the coupled layers and restriction now give
\[
    D(\eta_{B_{2R}}\Vert\mu_{B_{2R}})=o(R^{d-1})
\]
uniformly. Apply Lemma~\ref{lem:label} again on
$D=\bigcup_{x\in A}B_k(x)\subseteq B_{2R}$ for large $R$.
The entropy there is $o(|A|)$ and $|D|\le |B_k||A|$.
Thus the expected disagreement count is $o(|A|)$. Each
disagreement affects at most $|B_k|$ tests of entire
patches, proving the asserted bound in total variation.

Finally take the points of the translation subgroup in $B_R$
as centers. There are at least $cR^{d-1}$, by taking integer
combinations of the given vectors with coefficients of size
at most a sufficiently small multiple of $R$. Each distance
in the average is the distance at the origin by stationarity
and orthogonal invariance of $\mu$, even when the translations
of $\eta$ require compensating transformations. Thus it
vanishes for every fixed $k$, which proves equality.
\end{proof}

\section{Pointwise decay and finite differences}\label{sec:decay}

Put $\mu=\mu_\beta$. Write $G(x)=\mu_\beta(S_0\cdot S_x)$, $D_h F(x)=F(x+h)-F(x)$
and $|x|=\|x\|_\infty$. The notation $D^\alpha$ uses forward
unit coordinate differences.
\begin{theorem}\label{thm:decay}
For $0<\beta\le\beta_c$ and every multi-index $\alpha$,
\[
             |D^\alpha G(x)|\le C_{\alpha,d,n,\beta}
                        (1+|x|)^{2-d-|\alpha|}.
\]
\end{theorem}
For related uses of reflection positivity to compare correlations
at different sites see Lees and Taggi~\cite[Section 4]{LT}.
We choose the periodic lattice separately for each diagonal.
Theorem~\ref{thm:main}
identifies the limits. We use convexity on the space of
reflected observables, without a pointwise monotonicity
assumption on off-axis correlations.

\paragraph{The reflections.}
Use normals $h$ of the forms $\pm e_i$ and $\pm e_i\pm e_j$
for $i\ne j$. Put $a=h\cdot h$. For every integer $m$
the reflection
\[
             \vartheta_m(z)=z-(2z\cdot h/a+m)h
\]
about $z\cdot h=-ma/2$ preserves the lattice. The law $\mu$
is reflection positive for observables supported in the
closed upper half-space. That is,
$\mu(F\cdot\vartheta_m F)\ge0$ for every real vector-valued
local continuous test there, with the reflection acting
on the sites alone.

For an axial plane use ordinary even tori as in Section 2
of this paper. Through sites, condition on the two fixed
layers, leaving independent halves interchanged by the
reflection. Between sites use positive definiteness of the
crossing factors $\exp(\beta S_x\cdot S_y)$, by expansion
in tensor powers. For diagonal planes it suffices by symmetry
to take $h=e_1+e_2$ and the plane at zero. Use the quotient
by the period lattice generated by
\[
        L(e_1+e_2),\quad L(e_1-e_2),\quad Le_3,\ldots,Le_d .
\]
The level $z_1+z_2$ is well defined modulo $2L$.
Both level zero and level $L$ are fixed pointwise by the
reflection on the quotient. Steps change the level by at
most one. Conditioning on those two layers thus gives
independent reflected halves and the desired positivity.
Translations give every integer level. The shortest nonzero
period tends to infinity, so every local limit is Gibbs
and stationary. Theorem~\ref{thm:main} gives the same $\mu$ for all
these choices, proving the assertion.

\paragraph{Normal differences.}
More generally put $H(x)=\mu(F_0\cdot F_x)$ for a continuous
real vector function of a single spin, the same at each
site. For a finite list of sites $y_i$ with $y_i\cdot h\ge0$
let
\[
        A_m(i,j)=H(y_j-\vartheta_0 y_i+mh),\qquad m\ge0 .
\]
These are real symmetric matrices by reflection invariance.
Lattice symmetries preserve $\mu$ by stationary uniqueness.
For every $k\ge0$ let $B_m^k=(1-T)^k A_m$, where $T$
increments $m$. Then
\begin{equation}\label{mono}
          B_m^k\succeq0,\qquad
          B_m^k\preceq C_k (1+m)^{-k} A_0
              \quad\text{in positive semidefinite order}.
\end{equation}
For $k=2l$, use reflection about $\vartheta_m$ on the
observables
$\sum_{r=0}^l(-1)^r\binom lr F_{y_i+rh}$.
This gives the first assertion for even $k$ by convolution.
For odd $k$ the quadratic forms of $B_m^{k-1}$ are convex
in $m$ by positivity at $k+1$, and bounded, hence decreasing.
This proves positivity for every $k$ and also decrease at
every order. For the second assertion telescope
$B_m^{k-1}-B_{m+1}^{k-1}=B_m^k$ from $\lfloor m/2\rfloor$
through $m$. This bounds $B_m^k$ by
$2 B_{\lfloor m/2\rfloor}^{k-1}/(1+m)$, giving the claim
by induction starting with $A_m\preceq A_0$.

Let $M_H(R)=\sup_{|z|\ge R}|H(z)|$. For $R$ sufficiently
large and $x\cdot h\ge R/2$ take $p=\lfloor R/32\rfloor$,
$y_1=p h$, $y_2=x-2p h$. Both are on the allowed side.
The off-diagonal of $A_p$ is $H(x)$ and the two diagonal
arguments at $m=0$ have sup norm at least $R/32$.
By \eqref{mono} and Cauchy--Schwarz this gives
\begin{equation}\label{diff}
                  |D_h^k H(x)|\le C_k R^{-k} M_H(R/32).
\end{equation}

\paragraph{From averages to a point.}
By Lemma~\ref{lem:frombelow} and stationary uniqueness the spectral
measure of $G$ has density bounded by $C/|t|^2$ and no atom.
For a lattice box $A$ of side $l$ this implies
\[
          \sum_{u,v\in A}G(u-v)\le C l^{d+2}.
\]
Use the trivial Fourier sum bound $|A|$ below frequency
$1/l$ and Parseval above it. Also $G\ge0$ by the coordinate
expansion on the approximating tori. Using a box of side
$4r$ and counting pairs of each displacement gives
\begin{equation}\label{sum}
                       \sum_{|z|\le r}G(z)\le C r^2
                            \qquad(r\ge1).
\end{equation}

Fix $|x|=R$ and take $x_1=R$ by symmetry. The vectors
\[
 h_1=e_1,\qquad h_j=e_1+s_j e_j\quad(2\le j\le d),
 \qquad s_j\in\{\pm1\},\quad s_j x_j\ge0 ,
\]
form a unimodular basis and satisfy $h_j\cdot x\ge R$.
Thus \eqref{diff} applies throughout $|z-x|\le R/4$.
For $0<\delta<1/16$, each $z$ within $\delta R$ of $x$
is reached in at most $2d\delta R$ signed basis steps,
staying within $R/4$ if $\delta$ is small depending on $d$.
Telescoping the first difference and using \eqref{sum}
on averaging yields
\[
             G(x)\le C_\delta R^{2-d}
                            +C_d\delta M_G(R/32).
\]
The coefficient of $\delta$ is independent of $\delta$.
Using this for every $|x|\ge R$, take the supremum and
multiply by $R^{d-2}$. Choose $\delta$ with
$C_d\delta\,32^{d-2}<1/2$. Iteration down to a fixed
radius gives $M_G(R)\le C R^{2-d}$. The same basis paths
in \eqref{diff} now give the first coordinate differences
of order $R^{1-d}$.

\paragraph{Mixed differences.}
We give the remaining step for any $H$ as above satisfying
$M_H(R)\le C R^{-b}$, $b\ge0$. Near $x$ use coordinates
in the preceding basis, so $z=x+\sum n_j h_j$.
Take a smooth cutoff equal to one near zero and supported
on $\|n/R\|_\infty<1/(8d)$, by evaluating a fixed function
at $n/R$. Put $a(n)$ equal to this cutoff times $H(z)$.
For each fixed integer $m$, the pure differences along
these coordinates satisfy
\[
       \|a\|_2\le C R^{d/2-b},\qquad
       \|D_{e_j}^m a\|_2\le C_m R^{d/2-b-m}.
\]
Indeed the product rule uses pure normal differences from
\eqref{diff}, with the estimates valid also at the bounded
shifts arising there for $R$ large enough.

For $k=|\alpha|$ take $m>k+d/2$. In the $n$ coordinates
each original coordinate step, with either sign, is an integer vector of norm
at most two. Thus their product difference multiplier has
modulus at most $C_k |t|^k$ for frequencies on $[-\pi,\pi]^d$.
Fourier inversion, Parseval and Cauchy--Schwarz give
\begin{align*}
 |D^\alpha H(x)|
 &\le C_k
 \left(\int\frac{|t|^{2k}}{1+(R|t|)^{2m}}\,dt\right)^{1/2}
 \left(\|a\|_2^2+R^{2m}\sum_j\|D_{e_j}^m a\|_2^2\right)^{1/2}\\
 &\le C_k' R^{-b-k}.
\end{align*}
We used $\sum_j |e^{\mathrm i t_j}-1|^{2m}\ge c_m |t|^{2m}$
and that the cutoff is one on the finite difference stencil.
After $u=Rt$ the first integral is bounded by $R^{-d-2k}$
times $\int_{\mathbb R^d}|u|^{2k}/(1+|u|^{2m})\,du$,
finite by the strict choice of $m$.
Taking $F_i=S_i$ and $b=d-2$ proves Theorem~\ref{thm:decay}.\hfill$\square$

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{9}
\raggedright
\bibitem{ADS} M. Aizenman, H. Duminil-Copin and V. Sidoravicius,
Random currents and continuity of Ising model's spontaneous magnetization,
\emph{Commun. Math. Phys.} \textbf{334} (2015), 719--742.
\bibitem{Biskup} M. Biskup, Reflection positivity and phase transitions in
lattice spin models, in \emph{Methods of Contemporary Mathematical
Statistical Physics}, Lecture Notes in Mathematics \textbf{1970}
(2009), 1--86. We use the numbering in
\href{https://arxiv.org/abs/math-ph/0610025v2}{arXiv:math-ph/0610025v2}
\bibitem{CC} M. Campbell and L. Chayes,
The isotropic $O(3)$ model and the Wolff representation,
\emph{J. Phys. A: Math. Gen.} \textbf{31} (1998), L255--L259.
\bibitem{FSS} J. Fr\"ohlich, B. Simon and T. Spencer,
Infrared bounds, phase transitions and continuous symmetry breaking,
\emph{Commun. Math. Phys.} \textbf{50} (1976), 79--95.
\bibitem{Gang} Zhou Gang, On the continuity of phase transition of
three-dimensional square-lattice XY models,
\href{https://arxiv.org/abs/2503.08488}{arXiv:2503.08488}
\bibitem{GRST} N. Gozlan, C. Roberto, P.-M. Samson and P. Tetali,
Transport proofs of some discrete variants of the Pr\'ekopa--Leindler
inequality, \emph{Ann. Sc. Norm. Super. Pisa Cl. Sci.} (5)
\textbf{22} (2021), 1207--1232.
\href{https://arxiv.org/abs/1905.04038v1}{arXiv:1905.04038v1}
\bibitem{LT} B. Lees and L. Taggi,
Site-monotonicity properties for reflection positive measures with
applications to quantum spin systems,
\href{https://arxiv.org/abs/2002.12666}{arXiv:2002.12666}
\end{thebibliography}
\end{document}